\documentclass[12pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{txfonts}
\usepackage{microtype}
\usepackage{xcolor,graphicx,booktabs,array}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc,fit,backgrounds}
\usepackage{caption,needspace,placeins}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[colorlinks=true,allcolors=blue!65!black]{hyperref}
\hypersetup{pdftitle={Squashed entanglement and conditional entanglement of mutual information under separable instruments},pdfauthor={Mark M. Wilde}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\id}{\operatorname{id}}
\newcommand{\Ih}{I_{\mathrm h}}
\newcommand{\Esq}{E_{\mathrm{sq}}}
\newcommand{\EI}{E_I}
\newcommand{\TC}{\mathcal T}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\KDsep}{K_D^{\mathrm{public\,SEP}}}
\newcommand{\Psep}{P^{\mathrm{public\,SEP}}}
\newcommand{\cA}{\mathcal A}
\newcommand{\cB}{\mathcal B}
\newcommand{\cS}{\mathcal S}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\bra}[1]{\langle #1\rvert}
\newcommand{\norm}[1]{\left\|#1\right\|}
\definecolor{retain}{HTML}{24658A}
\definecolor{loss}{HTML}{9A5A19}
\definecolor{pale}{HTML}{EAF2F7}
\allowdisplaybreaks[2]
\AtBeginDocument{%
  \setlength{\abovedisplayskip}{6pt plus 2pt minus 3pt}%
  \setlength{\belowdisplayskip}{6pt plus 2pt minus 3pt}%
  \setlength{\abovedisplayshortskip}{4pt plus 2pt minus 2pt}%
}

\begin{document}
\thispagestyle{plain}
\vspace*{0.15in}
\begin{center}
{\LARGE\bfseries Squashed entanglement and conditional entanglement of mutual information under separable instruments\par}
\vspace{1.1em}
{\large Mark M. Wilde\par}
\vspace{0.5em}
{\itshape School of Electrical and Computer Engineering, Cornell University\\
Ithaca, New York, USA\par}
\vspace{0.9em}
{\large November 30, 2026\par}
\end{center}
\vspace{0.4em}
\begin{abstract}
We prove that bipartite squashed entanglement and, for any finite number of parties, conditional entanglement of mutual information (CEMI) cannot increase on average under separable instruments. These entanglement measures bound state conversion and secret-key extraction. In a fully resolved outcome, a separable instrument acts by a product of local operators; this class extends beyond local operations and classical communication. The bipartite theorem resolves a question from Christandl's 2006 thesis and follows from a stronger conditional-mutual-information inequality with arbitrary quantum side information and the outcome included in the conditioning. The CEMI theorem applies in finite dimensions and uses separate auxiliary systems. Its proof compares a joint state with the product of its local marginals and separates the change into nonnegative information losses. The results also constrain conversion with exactly returned, possibly correlated catalysts and secret-key extraction under public separable assistance. For ordinary multipartite squashed entanglement, strong monotonicity holds when local outcome effects commute at all but at most two parties, including finite adaptive compositions and combined or discarded outcomes. With the fully resolved outcome retained, conditional total correlation and its dual cannot increase on average under arbitrary separable instruments when all but at most two parties have classical inputs, with quantum side information and outputs allowed. Their sum obeys the same selective inequality without these restrictions; the individual inequalities and unrestricted multipartite squashed-entanglement monotonicity remain open. The proofs suggest a route to identifying further correlation measures that constrain multipartite protocols beyond local operations and classical communication.
\end{abstract}

\clearpage
\setcounter{tocdepth}{1}
{\small\tableofcontents}

\section{Introduction}\label{sec:introduction}

\subsection{Background and motivation}
We prove that bipartite squashed entanglement is nonincreasing on average under every separable instrument, resolving a question stated in Christandl's 2006 thesis \cite[p.~166]{Christandl2006}. This extends its monotonicity under local operations and classical communication (LOCC). In an LOCC protocol, two spatially separated parties, Alice and Bob, act on their respective systems and exchange classical messages. Separable operations are defined algebraically by Kraus operators that are tensor products across the two parties. Every LOCC protocol has this product structure, but some separable operations cannot be implemented by LOCC \cite{BennettEtAl1999,ChitambarEtAl2014}. For example, some sets of orthogonal product states can be perfectly distinguished by a separable measurement but not by LOCC. Monotonicity under this larger class therefore requires an additional argument.

Separable operations give an algebraic enlargement of the protocols available to two distant laboratories: a bound for this class constrains every LOCC protocol without reconstructing its sequence of messages. Our monotonicity theorem constrains state conversion by separable operations, secret-key extraction with public separable assistance, and conversions that borrow an entangled catalyst and return its state exactly. These applications require monotonicity for general mixed inputs and arbitrary quantum memories.

Squashed entanglement is defined by minimizing conditional mutual information over extensions of a bipartite state \cite{ChristandlWinter2004}:
\begin{equation}\label{eq:squashed-definition}
\Esq(A;B)_\rho\coloneqq
\frac12\inf\left\{
I(A;B|E)_\tau:
\Tr_E\tau_{ABE}=\rho_{AB}
\right\}.
\end{equation}
Here an extension $\tau_{ABE}$ is a state with the prescribed marginal $\rho_{AB}$, and the infimum ranges over auxiliary systems $E$ of every finite dimension, without a fixed dimension bound. No minimizing extension is assumed; finite-dimensional attainment can fail even for a two-qubit state \cite[Theorem~2]{AhmedSmith2026}. The measure quantifies how much correlation remains after conditioning on such a compatible auxiliary quantum system.  Christandl and Winter proved that squashed entanglement is nonincreasing on average under local instruments and, consequently, under LOCC \cite[Proposition~3]{ChristandlWinter2004}.

A second measure, conditional entanglement of mutual information (CEMI), was introduced by Yang, Horodecki, and Wang~\cite{YangHorodeckiWang2008}. Its multipartite definition gives each party a separate auxiliary quantum system and subtracts the correlations already present in those systems. It is additive and nonincreasing under LOCC, and its relation to local recoverability has been developed in~\cite{Wilde2015,BertaTomamichel2024}. We prove strong monotonicity under fully separable instruments for every finite number of parties. The separate auxiliary systems allow a direct proof by comparing the joint state with the product of its local marginals.

Squashed entanglement is already known to fail monotonicity under the still larger class of positive-partial-transpose-preserving (PPT-preserving) operations \cite[Corollary~4.21]{Christandl2006}. Such operations can prepare a PPT entangled state with positive squashed entanglement from a product input. The separable class is therefore a natural intermediate setting in which to ask how far the original monotonicity theorem extends.

For bipartite pure states, separable instruments and local operations with classical communication produce the same possible pure-state ensembles. This implies separable monotonicity for pure-state entanglement monotones and for extensions obtained by minimizing their average over pure-state decompositions, the convex-roof construction \cite[Section~III(v)--(vi)]{GheorghiuGriffiths2008}. Applied to the entropy of entanglement, that construction gives entanglement of formation. Some LOCC entanglement monotones increase under separable operations on mixed bipartite states \cite{ChitambarDuan2009}. Squashed entanglement instead optimizes over general quantum extensions, so the mixed-state question requires a different argument.

There is a classical antecedent to the information inequality considered here. Renner and Maurer proved that
\begin{equation}\label{eq:classical-predecessor}
I(X;Y)\geq I(X;Y|Z)
\end{equation}
holds for every input probability distribution on finite alphabets if and only if the fixed channel producing $Z$ has the form $p(z|x,y)=a_z(x)b_z(y)$ for nonnegative functions $a_z,b_z$ \cite[Theorem~3.1 of the extended version]{RennerMaurer2002}. The factors need not be normalized separately; the channel condition is $\sum_z a_z(x)b_z(y)=1$. To see this as a special case of a product-Kraus instrument, retain the classical labels $X,Y$ and take diagonal local factors with entries $\sqrt{a_z(x)}$ and $\sqrt{b_z(y)}$. Preexisting classical side information can be handled by applying \eqref{eq:classical-predecessor} at each of its values. The present theorem extends the sufficiency of this product condition to quantum inputs, noncommuting local filters, and quantum side information.

The obstacle is the joint completeness relation for a separable instrument:
\begin{equation}\label{eq:intro-completeness}
\sum_k A_k^\dagger A_k\otimes B_k^\dagger B_k=I_{AB}.
\end{equation}
This relation does not supply a sequence of local instruments to which local data processing can be applied. We instead bound the contribution of each outcome by the same bilinear function of $A_k^\dagger A_k$ and $B_k^\dagger B_k$, meaning a function linear in each argument separately. The completeness relation then determines the sum of these bounds exactly.

\subsection{Summary of results}
We begin with two bipartite monotonicity statements and their operational consequences. We then prove unrestricted multipartite CEMI monotonicity, followed by multipartite conditional-information and squashed-entanglement results under specified restrictions. All results in the main text apply to finite-dimensional quantum systems. Appendix~\ref{app:infinite} extends the bipartite results to separable infinite-dimensional Hilbert spaces using Shirokov's definitions: the direct squashed-entanglement definition covers countably separable instruments, and the universal extension also covers their strong closure. First, Theorem~\ref{thm:cmi} establishes
\begin{equation}\label{eq:intro-cmi}
I(A;B|E)_\rho\geq I(A';B'|EK)_\omega,
\end{equation}
where $\rho_{ABE}$ is an arbitrary state and $\omega_{A'B'EK}$ is obtained by applying a complete product-Kraus instrument to $AB$ and recording its outcome in $K$. Since $K$ is classical, the right side is the average conditional mutual information of the conditional output states.

Second, Corollary~\ref{cor:squashed} proves strong monotonicity of squashed entanglement under an arbitrary separable instrument $(\cS_j)_j$. Let $p_j\coloneqq\Tr[\cS_j(\rho_{AB})]$ be the probability of outcome $j$ and let $\omega^j_{A'B'}\coloneqq\cS_j(\rho_{AB})/p_j$ be its normalized output when $p_j>0$. Then
\begin{equation}\label{eq:intro-squashed}
\Esq(A;B)_\rho
\geq\sum_{j:p_j>0} p_j\Esq(A';B')_{\omega^j}.
\end{equation}
The instrument may combine several product Kraus operators into one reported outcome. In particular, squashed entanglement is nonincreasing under a separable channel when no outcome is reported.

The proof reduces the global completeness condition to a comparison of local information losses. The passage to squashed entanglement requires neither an optimal extension nor a bound on its dimension.

For CEMI, Theorem~\ref{thm:cemi-extension} proves an information inequality for every extension with separate local auxiliary systems. Corollary~\ref{cor:cemi} consequently establishes strong monotonicity under arbitrary fully separable instruments, including combined outcomes. The weighted theorem even permits product Kraus effects whose sum is at most the identity, without assuming a separable completion. The proof decomposes the decrease into nonnegative relative-entropy data-processing gaps. Corollary~\ref{cor:cemi-catalytic} applies the result to exactly returned catalysts, and Corollary~\ref{cor:cemi-conference} gives an unrestricted multipartite conference-key bound.

For ordinary multipartite conditional information, Theorem~\ref{thm:multi-effects} proves monotonicity of both conditional total correlation and conditional dual total correlation for arbitrary quantum inputs whenever all but at most two local effect families commute. The condition concerns the operators $K_{k,i}^{\dagger}K_{k,i}$ at a fixed party $i$ as the refined outcome $k$ varies. In particular, one commuting family suffices for three parties. Theorem~\ref{thm:multi-hybrid} gives a complementary extension: every complete separable instrument obeys both inequalities when all but at most two acted-on input registers are classical, while the conditioning system may be quantum. Both theorems allow arbitrary finite local dimensions and any finite number of outcomes.

The hybrid-input proof extends the rectangle argument used in the bipartite case to fixed reference operators and uses a recovery construction whose normalization is controlled by completeness. A coherent-copy argument then restores arbitrary quantum inputs under the commuting-effects hypothesis. Infimizing over extensions proves strong monotonicity of ordinary multipartite squashed entanglement for this instrument class and its finite adaptive compositions, including coarse outcomes. For unrestricted multipartite separable instruments, the sum of the two conditional information quantities is monotone. Monotonicity of either quantity separately, and of ordinary multipartite squashed entanglement on arbitrary mixed inputs, remains open in that generality. Table~\ref{multi:scope-table} summarizes these distinctions.

Corollaries~\ref{cor:state-key} and~\ref{cor:channel-key} apply this monotonicity to secret key. Using the approximate-private-state estimate of George, Hirche, Nuradha, and Wilde~\cite{GeorgeEtAlInPreparation}, they give the following finite-error bounds. For an output of key dimension $K$ with fidelity at least $1-\varepsilon$ to a private state,
\begin{align}
(1-2\varepsilon)\log_2K &\leq n\Esq(\rho)+h_2(\varepsilon),\label{eq:intro-key}\\
(1-2\varepsilon)\log_2K &\leq n\Esq(\mathcal N)+h_2(\varepsilon),\label{eq:intro-key-channel}
\end{align}
respectively, for $n$ copies of a state $\rho$ or $n$ adaptive uses of a channel $\mathcal N$, with public separable assistance and $0\le\varepsilon<1/2$. Here $h_2$ is the binary entropy, and the private-state and channel quantities are defined in Section~\ref{sec:key}.  The asymptotic numerical bounds are the familiar LOCC bounds; the new conclusion is their validity under public separable assistance. Finally, Corollary~\ref{cor:catalytic} proves that squashed entanglement remains nonincreasing under separable conversion with an initially independent catalyst whose marginal is returned exactly; correlations between the output and the returned catalyst are allowed.

\subsection{Paper organization}
Sections~\ref{sec:preliminaries}--\ref{sec:squashed} develop the bipartite theorem, from local entropy identities to conditional mutual information and squashed entanglement. Sections~\ref{sec:key}--\ref{sec:catalysis} give its operational applications. Section~\ref{sec:cemi} proves the unrestricted multipartite CEMI theorem and its catalytic consequence. Section~\ref{multi:section} states the multipartite extensions, explains the coherent-copy argument, and gives their consequences. Section~\ref{sec:conclusion} discusses remaining open questions. Appendix~\ref{app:hybrid-proof} proves the hybrid-input theorem, and Appendix~\ref{app:infinite} treats the bipartite results in infinite-dimensional systems.

\section{Preliminaries}\label{sec:preliminaries}
We first collect the tools needed to compare the outcomes of instruments. Unless stated otherwise in Appendix~\ref{app:infinite}, we take all Hilbert spaces and all outcome sets to be finite dimensional and finite, respectively. We write $d_A$ for the dimension of $A$, and similarly for other systems. The dimension of an auxiliary system may be arbitrarily large. We write $X\geq0$ for a positive semidefinite operator, $X>0$ for a positive definite operator, and $\norm{X}$ for the operator norm. The identity on $A$ is denoted by $I_A$. Identity operators and identity channels on unchanged systems are omitted when the meaning is unambiguous; for example, $\cA_j(x_{ABE})$ means $(\cA_j\otimes\id_{BE})(x_{ABE})$. Logarithms are base two, except for the explicitly stated natural-logarithm convention in Appendix~\ref{app:hybrid-proof}.

\subsection{Entropy identities and classical outcomes}
For a state $\rho_A$, the von Neumann entropy is defined as $H(A)_\rho\coloneqq-\Tr[\rho_A\log_2\rho_A]$, with $0\log_2 0\coloneqq0$. The conditional entropy is defined as $H(A|B)_\rho\coloneqq H(AB)_\rho-H(B)_\rho$, and mutual information as $I(A;B)_\rho\coloneqq H(A)_\rho+H(B)_\rho-H(AB)_\rho$. Conditional mutual information of a tripartite state $\rho_{ABE}$ is defined by
\begin{equation}\label{eq:cmi-definition}
I(A;B|E)_\rho\coloneqq
H(AE)_\rho+H(BE)_\rho-H(E)_\rho-H(ABE)_\rho.
\end{equation}
It is nonnegative by strong subadditivity \cite{LiebRuskai1973} and satisfies the chain rule
\begin{equation}\label{eq:chain-rule}
I(A;BC|E)_\rho
=I(A;B|E)_\rho+I(A;C|EB)_\rho.
\end{equation}
It is invariant under local isometries and nonincreasing under channels on $A$ or $B$. These facts are reviewed in \cite[Sections~5.2--5.3 and~11.7--11.9]{Wilde2017}. For example, an isometric extension $U\colon A\to A'F$ of a channel gives
\begin{equation}\label{eq:local-data-processing}
I(A;B|E)_\rho
=I(A'F;B|E)_{U\rho U^\dagger}
\geq I(A';B|E)_{\Tr_F[U\rho U^\dagger]},
\end{equation}
where the inequality follows by the chain rule and nonnegativity of the remaining conditional mutual information.

Instrument outputs are naturally unnormalized. To keep their probabilities inside the formulas, for a positive semidefinite operator $x_{ABE}$ set
\begin{equation}\label{eq:homogeneous-cmi}
\Ih(A;B|E)_x\coloneqq
\begin{cases}
(\Tr x)I(A;B|E)_{x/\Tr x},&\Tr x>0,\\
0,&x=0.
\end{cases}
\end{equation}
This quantity is homogeneous: $\Ih(A;B|E)_{tx}=t\Ih(A;B|E)_x$ for $t\geq0$. It also equals the four-entropy expression in \eqref{eq:cmi-definition} with $H(x)\coloneqq-\Tr[x\log_2x]$ applied to the unnormalized marginals. Indeed, for a state $\sigma$,
\begin{equation}\label{eq:entropy-scaling}
H(t\sigma)=tH(\sigma)-t\log_2t,
\end{equation}
and the four extra terms cancel. Thus $\Ih$ is continuous on all positive semidefinite operators in a fixed finite dimension. Nonnegativity, the chain rule, and local data processing carry over by homogeneity.

If $K$ records an outcome in an orthonormal basis $(\ket{k}_K)_k$ and $\omega_{ABEK}=\sum_k x^k_{ABE}\otimes\ket{k}\bra{k}_K$ with $x^k\geq0$, then
\begin{equation}\label{eq:classical-average}
\Ih(A;B|EK)_\omega=\sum_k\Ih(A;B|E)_{x^k}.
\end{equation}
For unnormalized blocks, $H(\bigoplus_k x^k)=\sum_k H(x^k)$; applying this identity to the four marginals proves \eqref{eq:classical-average}. Each block entropy already includes its trace-scaling term from \eqref{eq:entropy-scaling}. For a normalized $\omega$, the result is the usual expression as an average over $k$.

\subsection{Local and separable instruments}
A local instrument $(\cA_j)_j$ on $A$ consists of completely positive, trace-nonincreasing linear transformations whose sum is a channel. Its corresponding channel with an outcome register is given by
\begin{equation}\label{eq:local-instrument}
\cA\colon A\to A'J,
\qquad
\cA(x)=\sum_j\cA_j(x)\otimes\ket{j}\bra{j}_J.
\end{equation}
We will repeatedly use the following selective form of local data processing. It is the local-instrument argument underlying the original monotonicity proof for squashed entanglement \cite[Proposition~3]{ChristandlWinter2004}.

\begin{lemma}[Local instruments]\label{lem:local}
Let $x_{ABE}\geq0$ and let $(\cA_j)_j$ be a local instrument on $A$. Then
\begin{equation}\label{eq:local-strong}
\Ih(A;B|E)_x\geq\sum_j\Ih(A';B|E)_{\cA_j(x)}.
\end{equation}
The corresponding statement holds for an instrument on $B$.
\end{lemma}
\begin{proof}
Retain the outcome $J$ in $\omega\coloneqq\cA(x)$ and calculate
\begin{align}
\Ih(A;B|E)_x
&\geq\Ih(A'J;B|E)_\omega\label{eq:local-proof-dpi}\\
&=\Ih(J;B|E)_\omega+\Ih(A';B|EJ)_\omega\label{eq:local-proof-chain}\\
&\geq\sum_j\Ih(A';B|E)_{\cA_j(x)}.\label{eq:local-proof-average}
\end{align}
Equation~\eqref{eq:local-proof-dpi} follows from local data processing. Equation~\eqref{eq:local-proof-chain} follows from the chain rule. The last line follows from nonnegativity and \eqref{eq:classical-average}.
\end{proof}

A separable instrument $(\cS_j)_j$ from $AB$ to $A'B'$ has a product-Kraus representation
\begin{equation}\label{eq:separable-instrument}
\cS_j(x)=\sum_\ell(A_{j\ell}\otimes B_{j\ell})x
(A_{j\ell}\otimes B_{j\ell})^\dagger,
\end{equation}
where $A_{j\ell}\colon A\to A'$ and $B_{j\ell}\colon B\to B'$ obey
\begin{equation}\label{eq:coarse-completeness}
\sum_{j,\ell}A_{j\ell}^\dagger A_{j\ell}\otimes
B_{j\ell}^\dagger B_{j\ell}=I_{AB}.
\end{equation}
Retaining both indices gives a refined instrument with one product Kraus operator per outcome. Retaining only $j$ gives the reported, possibly coarse outcome. The conditional-mutual-information theorem concerns the refined instrument; the squashed-entanglement corollary applies to the full definition \eqref{eq:separable-instrument}.

\Needspace{23\baselineskip}
\section{Conditional mutual information under separable instruments}\label{sec:cmi}
We now prove the average monotonicity statement. No operation acts on the conditioning system $E$. It need not be classical, and neither party is assumed to have access to it. Its conditional state may depend on the outcome.

\begin{theorem}[Conditional mutual information]\label{thm:cmi}
Let $\rho_{ABE}$ be a state on finite-dimensional systems, and let $A_k\colon A\to A'$ and $B_k\colon B\to B'$ be a finite family of operators satisfying
\begin{equation}\label{eq:theorem-completeness}
\sum_kA_k^\dagger A_k\otimes B_k^\dagger B_k=I_{AB}.
\end{equation}
Define
\begin{equation}\label{eq:theorem-outputs}
x^k_{A'B'E}\coloneqq
(A_k\otimes B_k\otimes I_E)\rho_{ABE}
(A_k\otimes B_k\otimes I_E)^\dagger.
\end{equation}
Then
\begin{equation}\label{eq:main-cmi}
I(A;B|E)_\rho\geq\sum_k\Ih(A';B'|E)_{x^k}.
\end{equation}
Equivalently, for $\omega_{A'B'EK}\coloneqq\sum_kx^k_{A'B'E}\otimes\ket{k}\bra{k}_K$,
\begin{equation}\label{eq:main-flagged}
I(A;B|E)_\rho\geq I(A';B'|EK)_\omega.
\end{equation}
For each $p_k\coloneqq\Tr x^k>0$, the contribution in \eqref{eq:main-cmi} is $p_kI(A';B'|E)_{x^k/p_k}$; a zero-probability outcome contributes zero.
\end{theorem}

\begin{remark}[The outcome register is essential]\label{rem:flag}
Theorem~\ref{thm:cmi} conditions on the refined outcome $K$. Without this register, even mutual information can increase under shared random local unitaries. For qubits $A$ and $B$, the channel with product Kraus operators $I_A\otimes I_B/\sqrt2$ and $X_A\otimes X_B/\sqrt2$, where $X$ interchanges $\ket0$ and $\ket1$, sends $\ket{00}\bra{00}$ to
\begin{equation}\label{eq:shared-randomness-example}
\frac12\ket{00}\bra{00}+\frac12\ket{11}\bra{11}.
\end{equation}
The input mutual information is zero and the unflagged output mutual information is one bit. Given the Kraus outcome, each output is a product state and the conditional mutual information is zero. In the squashed-entanglement corollary, an output extension will retain the refined label even when the physical output does not.
\end{remark}

The proof has two parts. We first compare the losses caused by two local instruments. Applying this comparison to binary instruments gives an inequality for four nearby filtered states. We then take a mixed partial derivative. The resulting bilinear expression can be summed using \eqref{eq:theorem-completeness}, even though the given separable instrument need not be a sequence of local instruments.

\subsection{The loss caused by a local instrument}\label{sec:loss}
We need to understand how Bob's information loss changes when Alice first applies an instrument. The following identity expresses that loss as a sum of two nonnegative conditional mutual informations, each of which obeys Lemma~\ref{lem:local}.

\begin{lemma}[Local information loss]\label{lem:loss}
Let $\cB\colon B\to B'K$ be a channel with a classical outcome register $K$. For $x_{ABE}\geq0$, define
\begin{equation}\label{eq:loss-definition}
\ell_{\cB}(x)\coloneqq
\Ih(A;B|E)_x-\Ih(A;B'|EK)_{\cB(x)}.
\end{equation}
Then $\ell_{\cB}(x)\geq0$. For every local instrument $(\cA_j)_j$ on $A$,
\begin{equation}\label{eq:loss-monotonicity}
\ell_{\cB}(x)\geq\sum_j\ell_{\cB}(\cA_j(x)).
\end{equation}
In each term on the right, the first system in \eqref{eq:loss-definition} is the output system of $\cA_j$.
\end{lemma}
\begin{proof}
Choose an isometric extension $V\colon B\to B'KZ$ of $\cB$, so that $\cB(x)=\Tr_Z[VxV^\dagger]$, and set $\xi_{AB'KZE}\coloneqq VxV^\dagger$. The marginal after tracing out $Z$ is classical on $K$; $K$ need not be classical in the full dilated state. The chain rule is valid in either case. Expanding in the order $K$, $B'$, $Z$ gives
\begin{align}
\Ih(A;B|E)_x
&=\Ih(A;B'KZ|E)_\xi\label{eq:loss-isometry}\\
&=\Ih(A;K|E)_\xi+\Ih(A;B'|EK)_\xi
  +\Ih(A;Z|EB'K)_\xi.\label{eq:loss-chain}
\end{align}
The middle term depends only on $\Tr_Z\xi=\cB(x)$. Subtracting it gives
\begin{equation}\label{eq:loss-identity}
\ell_{\cB}(x)
=\Ih(A;K|E)_\xi+\Ih(A;Z|EB'K)_\xi.
\end{equation}
The first term is correlation with Bob's recorded outcome. The second is correlation with the discarded system, conditioned on the remaining output and the record. Both terms are nonnegative, and in each term $A$ is an unconditioned system. Lemma~\ref{lem:local} therefore applies to each term for Alice's instrument. Since that instrument commutes with $V$, its conditional outputs are $V\cA_j(x)V^\dagger$. The sum of the two corresponding conditional mutual informations is exactly $\ell_{\cB}(\cA_j(x))$, which proves \eqref{eq:loss-monotonicity}.
\end{proof}

\begin{figure}[t]
\centering
% BEGIN embedded figures/loss_decomposition.tex
\begin{tikzpicture}[x=1cm,y=1cm,>=Latex,font=\small]
\draw[->,thick] (0,3.3) -- (10.9,3.3) node[right] {$A$};
\node[left] at (0,3.3) {$A$};
\draw[->,thick] (0,1.85) -- (3.25,1.85);
\node[left] at (0,1.85) {$B$};
\draw[rounded corners=2pt,thick,fill=pale] (3.25,0.65) rectangle (5.1,2.7);
\node at (4.175,1.7) {$V$};
\draw[->,thick] (5.1,2.3) -- (10.9,2.3) node[right] {$B'$};
\draw[->,thick] (5.1,1.7) -- (10.9,1.7) node[right] {$K$};
\draw[->,thick] (5.1,1.1) -- (10.9,1.1) node[right] {$Z$};
\draw[->,thick] (0,0) -- (10.9,0) node[right] {$E$};
\node[left] at (0,0) {$E$};
\node[anchor=west] at (0,3.85) {Input: $x_{ABE}$};
\node[anchor=east] at (10.9,3.85) {Dilated output: $\xi_{AB'KZE}$};
\node[draw=loss,rounded corners=2pt,text=loss,inner sep=6pt] at (1.45,-1.0) {$\Ih(A;K|E)_\xi$};
\node at (3.05,-1.0) {$+$};
\node[draw=retain,rounded corners=2pt,text=retain,fill=pale,inner sep=6pt] at (5.4,-1.0) {$\Ih(A;B'|EK)_\xi$};
\node at (7.7,-1.0) {$+$};
\node[draw=loss,rounded corners=2pt,text=loss,inner sep=6pt] at (10,-1.0) {$\Ih(A;Z|EB'K)_\xi$};
\node[text=loss] at (1.45,-1.65) {correlation with $K$};
\node[text=retain] at (5.4,-1.65) {retained output sum};
\node[text=loss] at (10,-1.65) {correlation with $Z$};
\end{tikzpicture}
% END embedded figures/loss_decomposition.tex
\caption{Decomposing the loss caused by Bob's instrument. The isometry $V\colon B\to B'KZ$ acts only on $B$. The chain rule splits $\Ih(A;B'KZ|E)_\xi$ into the three displayed terms. The middle term is the weighted output sum, or the output average when $x$ is normalized. The other two terms constitute the loss and separately obey local data processing on $A$. All dilation wires are quantum wires. The conditioning system $E$ is unchanged, and $Z$ is the environment discarded by Bob's channel.}
\label{fig:loss}
\end{figure}

\Needspace{7\baselineskip}
\subsection{Two binary instruments}\label{sec:binary}
Figure~\ref{fig:loss} summarizes the loss comparison. We apply it to two local binary instruments. Scaling a positive operator by a small parameter makes it an allowed outcome effect; its complement stays close to the identity. Applying this construction on both sides compares an arbitrary product filter with four filters near the identity, where one mixed derivative will control every outcome.

Fix the input state $\rho_{ABE}$. For positive semidefinite $P$ on $A$ and $Q$ on $B$, set
\begin{align}
x_{ABE}(P,Q)&\coloneqq
(\sqrt P\otimes\sqrt Q\otimes I_E)\rho_{ABE}
(\sqrt P\otimes\sqrt Q\otimes I_E),\label{eq:filtered-state}\\
\phi(P,Q)&\coloneqq\Ih(A;B|E)_{x(P,Q)}.\label{eq:filter-function}
\end{align}
The operators $P,Q$ need not be bounded above by the identity: joint product-Kraus completeness does not require each local factor to be a contraction. Equation~\eqref{eq:homogeneous-cmi} makes $\phi$ well defined for these unnormalized inputs, and gives
\begin{equation}\label{eq:separate-homogeneity}
\phi(aP,bQ)=ab\phi(P,Q)\qquad(a,b\geq0).
\end{equation}
In formulas involving $\phi$, an identity in the first slot acts on $A$ and an identity in the second slot acts on $B$.

Choose $s,t>0$ small enough that $I-sP>0$ and $I-tQ>0$. Alice's two Kraus operators are $\sqrt{sP}$ and $\sqrt{I-sP}$; Bob's are $\sqrt{tQ}$ and $\sqrt{I-tQ}$. Each pair defines a complete local instrument. Their joint outcome using $\sqrt{sP}$ and $\sqrt{tQ}$ has unnormalized output $st\,x(P,Q)$, whose contribution to the average conditional mutual information is $st\phi(P,Q)$. The complementary outcomes involve filters near the identity. Only operators on different tensor factors are commuted here; no commutation with $\rho$ is assumed.

The following lemma is the central comparison. It turns two applications of local monotonicity into a bound involving both filters.

\begin{lemma}[Rectangle inequality]\label{lem:rectangle}
Let $\phi$ be defined by \eqref{eq:filtered-state}--\eqref{eq:filter-function}, let $P,Q\geq0$, and choose $s,t>0$ such that $I-sP>0$ and $I-tQ>0$. Define
\begin{equation}
R_{s,t}(P,Q)\coloneqq\phi(I,I)-\phi(I-sP,I)-\phi(I,I-tQ)+\phi(I-sP,I-tQ).\label{eq:rectangle-second}
\end{equation}
Then
\begin{equation}\label{eq:rectangle}
R_{s,t}(P,Q)\geq st\phi(P,Q).
\end{equation}
\end{lemma}
\begin{proof}
For $X\geq0$, Bob's binary instrument has loss
\begin{equation}\label{eq:binary-loss}
D_t(X)\coloneqq\phi(X,I)-t\phi(X,Q)-\phi(X,I-tQ).
\end{equation}
Writing $\cB_t$ for Bob's flagged binary instrument, \eqref{eq:classical-average} and homogeneity give $D_t(X)=\ell_{\cB_t}(x(X,I))$. Lemma~\ref{lem:loss} therefore gives $D_t(X)\geq0$. Alice's binary instrument sends $\rho=x(I,I)$ to $x(sP,I)$ and $x(I-sP,I)$. Applying the same lemma and homogeneity gives
\begin{equation}\label{eq:binary-loss-comparison}
D_t(I)\geq sD_t(P)+D_t(I-sP)\geq D_t(I-sP).
\end{equation}
Expanding the difference and collecting the four terms in $R_{s,t}$ gives
\begin{align}
D_t(I)-D_t(I-sP)
&=\phi(I,I)-\phi(I-sP,I)-\phi(I,I-tQ) \notag \\
&\quad{}+\phi(I-sP,I-tQ)-t\phi(I,Q)+t\phi(I-sP,Q)\label{eq:binary-cancellation-expanded-b}\\
&=R_{s,t}(P,Q)-t\bigl[\phi(I,Q)-\phi(I-sP,Q)\bigr].\label{eq:binary-cancellation}
\end{align}
This difference is nonnegative by \eqref{eq:binary-loss-comparison}.

To bound the bracketed term $\bigl[\phi(I,Q)-\phi(I-sP,Q)\bigr]$ in \eqref{eq:binary-cancellation}, apply Alice's same instrument to $x(I,Q)$. The two outputs are $x(sP,Q)$ and $x(I-sP,Q)$, so Lemma~\ref{lem:local} gives
\begin{equation}\label{eq:alice-binary}
\phi(I,Q)\geq s\phi(P,Q)+\phi(I-sP,Q).
\end{equation}
Solving \eqref{eq:binary-cancellation} for $R_{s,t}$ and then using these two inequalities yields
\begin{align}
R_{s,t}(P,Q)
&=D_t(I)-D_t(I-sP)+t\bigl[\phi(I,Q)-\phi(I-sP,Q)\bigr]\label{eq:rectangle-rearranged}\\
&\geq t\bigl[\phi(I,Q)-\phi(I-sP,Q)\bigr]\label{eq:rectangle-drop-loss}\\
&\geq st\phi(P,Q).\label{eq:rectangle-proof-final}
\end{align}
This proves \eqref{eq:rectangle}.
\end{proof}

The four terms in $R_{s,t}$ measure the change that depends jointly on both filtering parameters. They bound the contribution of an arbitrary product filter, even when that filter is not itself part of a local protocol.

\subsection{A bilinear bound from an ordinary mixed derivative}\label{sec:bilinear}
The inequality \eqref{eq:rectangle} holds for all positive semidefinite $P,Q$. We now extract from it a single bilinear bound, so that the product completeness relation can be used. This is the only calculus step of the proof.

Assume for the moment that $\rho_{ABE}>0$; this restriction will be removed in Section~\ref{sec:completion}. Then $\phi(P,Q)$ is twice continuously differentiable near $(I,I)$, regarding Hermitian matrices as real coordinate vectors. Indeed, positive definite filters preserve positive definiteness of $x(P,Q)$ and of its marginals, so all relevant spectra remain positive in a neighborhood. Square roots and logarithms are smooth there.

For completeness, this smoothness follows from the power series for $\sqrt{1-z}$ and $\ln(1-z)$. Near a fixed positive definite matrix $Y$, choose $c>0$ so that $Z\coloneqq I-Y/c$ satisfies $\norm{Z}\le r<1$ uniformly in a neighborhood. For a matrix direction $T$, the product rule gives $\left.\frac{d}{dh}(Z+hT)^n\right|_{h=0}=\sum_{j=0}^{n-1}Z^jTZ^{n-1-j}$ for $n\geq1$. Its norm is at most $nr^{n-1}\norm{T}$; a second derivative has $n(n-1)$ similarly bounded terms. These polynomial factors preserve uniform convergence of the two power series and their first two coordinate derivatives on a smaller neighborhood.

For Hermitian $P,Q$, set $f(u,v)\coloneqq\phi(I-uP,I-vQ)$ and define the scalar mixed derivative
\begin{equation}\label{eq:bilinear-definition}
b(P,Q)\coloneqq
\left.\frac{\partial^2}{\partial u\,\partial v}
f(u,v)\right|_{u=v=0}.
\end{equation}
The arguments remain positive definite for all sufficiently small real $u,v$. For $P,Q\geq0$, the four-term difference is an iterated difference of $f$. Applying the fundamental theorem of calculus first in $u$ and then in $v$ gives
\begin{align}
R_{s,t}(P,Q)
&=\bigl[f(s,t)-f(0,t)\bigr]-\bigl[f(s,0)-f(0,0)\bigr]\label{eq:rectangle-as-f}\\
&=\int_0^s\left[
\frac{\partial f}{\partial u}(u,t)
-\frac{\partial f}{\partial u}(u,0)
\right]\,du\label{eq:rectangle-ftc-once}\\
&=\int_0^s\!\int_0^t
\frac{\partial^2 f}{\partial u\,\partial v}(u,v)\,dv\,du.\label{eq:rectangle-ftc-twice}
\end{align}
The order of differentiation can be interchanged because $f$ is twice continuously differentiable. Divide by $st$ and substitute $u=s\alpha$, $v=t\beta$:
\begin{equation}\label{eq:rectangle-integral}
\frac{R_{s,t}(P,Q)}{st}
=\int_0^1\!\int_0^1 \frac{\partial^2 f}{\partial u\,\partial v}(s\alpha,t\beta)\,d\beta\,d\alpha.
\end{equation}
Continuity at $(0,0)$ makes the integrand converge uniformly on the unit square to $\frac{\partial^2 f}{\partial u\,\partial v}(0,0)=b(P,Q)$ as $s,t\downarrow0$. Thus
\begin{equation}\label{eq:rectangle-derivative-limit}
\lim_{s,t\downarrow0}\frac{R_{s,t}(P,Q)}{st}=b(P,Q).
\end{equation}
Lemma~\ref{lem:rectangle} bounds each quotient below by the same number $\phi(P,Q)$. Taking this limit therefore proves
\begin{equation}\label{eq:bilinear-bound}
b(P,Q)\geq\phi(P,Q)\qquad(P,Q\geq0).
\end{equation}
Even when $P$ or $Q$ is singular, all differentiated arguments are near the identity; no derivative at a singular filter is taken. Figure~\ref{fig:rectangle} depicts the difference and its limiting derivative.

\begin{figure}
\centering
% BEGIN embedded figures/mixed_difference.tex
\begin{tikzpicture}[x=1cm,y=1cm,>=Latex,font=\small]
\fill[pale] (0,0) rectangle (4,2.35);
\draw[->] (-0.5,0) -- (4.7,0) node[right] {$u$};
\draw[->] (0,-0.45) -- (0,2.95) node[above] {$v$};
\draw[dashed,retain] (4,0) -- (4,2.35) -- (0,2.35);
\node[below] at (4,-0.03) {$s$};
\node[left] at (-0.03,2.35) {$t$};
\node[below left] at (0,0) {$0$};
\foreach \x/\y in {0/0,4/0,0/2.35,4/2.35}{\fill[retain] (\x,\y) circle (2pt);}
\node[above right,retain] at (0,0.1) {$+f(0,0)$};
\node[above left,loss] at (4,0.1) {$-f(s,0)$};
\node[below right,loss] at (0,2.23) {$-f(0,t)$};
\node[below left,retain] at (4,2.23) {$+f(s,t)$};
\node[align=center] at (2,1.16) {area $st$};
\draw[->,thick,retain] (5,1.16) -- (6,1.16);
\node[align=left,anchor=west] at (6.25,1.16) {$\displaystyle \frac{R_{s,t}(P,Q)}{st}\geq\phi(P,Q)$\\[13pt]
$\displaystyle \frac{R_{s,t}(P,Q)}{st}\longrightarrow b(P,Q)$};
\end{tikzpicture}
% END embedded figures/mixed_difference.tex
\caption{From the rectangle inequality to a mixed derivative. For fixed $P,Q\geq0$, the corners contribute $f(0,0)-f(s,0)-f(0,t)+f(s,t)$, where $f(u,v)=\phi(I-uP,I-vQ)$. Dividing by the area $st$ gives the average mixed partial derivative in \eqref{eq:rectangle-integral}. Continuity makes this average converge to $b(P,Q)$. Lemma~\ref{lem:rectangle} bounds every average below by $\phi(P,Q)$. The picture represents the rectangle in the $(u,v)$ parameter plane.}
\label{fig:rectangle}
\end{figure}

The next lemma explains why the same derivative controls all outcomes. A bilinear function of two local effects is a linear functional of their tensor product, so product completeness determines its sum over outcomes. We verify this using ordinary real coordinates for Hermitian matrices.

Continue to assume $\rho_{ABE}>0$. Choose orthonormal Hermitian bases $(F_a)_a$ on $A$ and $(G_b)_b$ on $B$ for the inner product $\Tr[XY]$. Write
\begin{align}
P&=\sum_a p_aF_a,\qquad p_a\coloneqq\Tr[F_aP],\label{eq:coordinates}\\
Q&=\sum_b q_bG_b,\qquad q_b\coloneqq\Tr[G_bQ],\label{eq:coordinates-q}
\end{align}
and set
\begin{equation}\label{eq:mixed-coefficients}
c_{ab}\coloneqq
\left.\frac{\partial^2}{\partial r\,\partial w}
\phi(I+rF_a,I+wG_b)\right|_{r=w=0}.
\end{equation}
Here $r,w$ are real and sufficiently close to zero. For example, $|r|\norm{F_a}<1$ and $|w|\norm{G_b}<1$ ensure that both arguments are positive definite, with either sign of each parameter.
\Needspace{8\baselineskip}
\begin{lemma}[Bilinearity and completeness]\label{lem:bilinear}
For the coordinates above, the function $b$ in \eqref{eq:bilinear-definition} is given by
\begin{equation}\label{eq:coordinate-bilinear}
b(P,Q)=\sum_{a,b}c_{ab}p_aq_b.
\end{equation}
In particular, if $\sum_kP_k\otimes Q_k=I_A\otimes I_B$, then
\begin{equation}\label{eq:bilinear-sum}
\sum_kb(P_k,Q_k)=b(I_A,I_B)=\phi(I_A,I_B).
\end{equation}
\end{lemma}
\begin{proof}
Let $\mathbf z=(z_a)_a$ and $\mathbf w=(w_b)_b$ be real coordinate vectors in the open neighborhood of the origin specified by $\norm{\sum_a z_aF_a}<1$ and $\norm{\sum_b w_bG_b}<1$. The two perturbations are Hermitian, so these bounds make $I+\sum_a z_aF_a$ and $I+\sum_b w_bG_b$ positive definite. For the orthonormal bases above, it is enough that $\sum_a z_a^2<1$ and $\sum_b w_b^2<1$, because the operator norm is bounded by the Hilbert--Schmidt norm. The coordinates may have either sign. On this neighborhood, define
\begin{equation}\label{eq:coordinate-function}
G(\mathbf z,\mathbf w)\coloneqq
\phi\left(I+\sum_a z_aF_a,\ I+\sum_b w_bG_b\right).
\end{equation}
It is twice continuously differentiable near $(\mathbf0,\mathbf0)$, and $c_{ab}=\frac{\partial^2 G}{\partial z_a\,\partial w_b}(\mathbf0,\mathbf0)$. With $\mathbf p=(p_a)_a$ and $\mathbf q=(q_b)_b$, substitution of \eqref{eq:coordinates}--\eqref{eq:coordinates-q} and two applications of the chain rule give
\begin{align}
f(u,v)&=G(-u\mathbf p,-v\mathbf q),\\
\frac{\partial f}{\partial v}(u,v)
&=-\sum_b q_b\frac{\partial G}{\partial w_b}(-u\mathbf p,-v\mathbf q),\\
\frac{\partial^2 f}{\partial u\,\partial v}(u,v)
&=\sum_{a,b}p_aq_b
\frac{\partial^2 G}{\partial z_a\,\partial w_b}(-u\mathbf p,-v\mathbf q).\label{eq:coordinate-second-derivative}
\end{align}
Evaluating the last line at $u=v=0$ proves \eqref{eq:coordinate-bilinear}. The coefficients $c_{ab}$ depend on the input and the bases, not on $P,Q$.

For the completeness statement, let $p_{ka}=\Tr[F_aP_k]$ and $q_{kb}=\Tr[G_bQ_k]$. The trace of a tensor product factors, so
\begin{align}
\sum_k p_{ka}q_{kb}
&=\Tr\left[(F_a\otimes G_b)\sum_kP_k\otimes Q_k\right]\\
&=\Tr[F_a]\Tr[G_b].\label{eq:completeness-coordinates}
\end{align}
Using the same coefficients for every $k$, we obtain
\begin{align}
\sum_kb(P_k,Q_k)
&=\sum_{a,b}c_{ab}\sum_kp_{ka}q_{kb}\label{eq:bilinear-sum-interchange}\\
&=\sum_{a,b}c_{ab}\Tr[F_a]\Tr[G_b]
=b(I_A,I_B).\label{eq:bilinear-sum-identity}
\end{align}
The last equality uses \eqref{eq:coordinate-bilinear} and the identity coordinates $p_a=\Tr[F_aI_A]=\Tr[F_a]$, $q_b=\Tr[G_bI_B]=\Tr[G_b]$. All sums are finite. Only joint completeness has been used.

\Needspace{4\baselineskip}
Finally, apply separate homogeneity \eqref{eq:separate-homogeneity} along the two identity directions. For $u,v$ near zero, $1-u$ and $1-v$ are positive, and
\begin{align}
\phi((1-u)I,(1-v)I)&=(1-u)(1-v)\phi(I,I),\label{eq:identity-homogeneity}\\
\frac{\partial^2}{\partial u\,\partial v}\phi((1-u)I,(1-v)I)&=\phi(I,I).\label{eq:identity-second-derivative}
\end{align}
Evaluating at $u=v=0$ gives
\begin{equation}\label{eq:identity-derivative}
b(I,I)=\phi(I,I),
\end{equation}
which completes \eqref{eq:bilinear-sum}.
\end{proof}

The bound \eqref{eq:bilinear-bound} and Lemma~\ref{lem:bilinear} supply everything needed for the main theorem. 

\subsection{Completing the proof of Theorem~\ref{thm:cmi}}\label{sec:completion}
We now relate the given product Kraus operators to the positive filters and sum the bilinear bound. We first keep the temporary assumption $\rho_{ABE}>0$ and then remove it by continuity.

\begin{proof}[Proof of Theorem~\ref{thm:cmi}]
Set $P_k\coloneqq A_k^\dagger A_k$ and $Q_k\coloneqq B_k^\dagger B_k$. Polar decomposition gives $A_k=U_k\sqrt{P_k}$ and $B_k=V_k\sqrt{Q_k}$, where $U_k,V_k$ are isometries on the supports of $P_k,Q_k$, respectively. The positive operator $x(P_k,Q_k)$ is supported on these local supports. Consequently, applying $U_k\otimes V_k$ preserves each entropy entering its homogeneous conditional mutual information, even if the input and output dimensions differ. Hence
\begin{equation}\label{eq:polar-identification}
\Ih(A';B'|E)_{x^k}=\phi(P_k,Q_k).
\end{equation}
Using the bound and the completeness relation, we find
\begin{align}
I(A;B|E)_\rho
&=\phi(I,I)\label{eq:main-summation-input}\\
&=b(I,I)\label{eq:main-summation-identity}\\
&=\sum_kb(P_k,Q_k)\label{eq:main-summation-completeness}\\
&\geq\sum_k\phi(P_k,Q_k)\label{eq:main-summation-bound}\\
&=\sum_k\Ih(A';B'|E)_{x^k}.\label{eq:main-summation}
\end{align}
The first equality follows from the definition of $\phi$. The next two follow from Lemma~\ref{lem:bilinear}, using \eqref{eq:theorem-completeness}. The inequality follows from \eqref{eq:bilinear-bound}, and the last equality follows from \eqref{eq:polar-identification}.

For an arbitrary, possibly singular state, let
\begin{equation}\label{eq:faithful-approximation}
\rho_{ABE}^{\varepsilon}
\coloneqq(1-\varepsilon)\rho_{ABE}
+\varepsilon\frac{I_{ABE}}{d_Ad_Bd_E},
\qquad 0<\varepsilon<1.
\end{equation}
Apply the established inequality to $\rho^{\varepsilon}$ with the same finite instrument. The bilinear expression has already been eliminated, so no continuity of its derivatives at a singular input is needed. Each unnormalized output converges to $x^k$ as $\varepsilon\downarrow0$. The four-entropy expression for $\Ih$ is continuous, including at a zero operator. Taking the limit proves \eqref{eq:main-cmi}. Equation~\eqref{eq:classical-average} gives the equivalent form \eqref{eq:main-flagged}.
\end{proof}

\section{Squashed entanglement under separable instruments}\label{sec:squashed}
The refined-outcome theorem implies monotonicity of squashed entanglement even when some or all outcome information is discarded. The reason is that an extension of an output state is free to retain the unreported refinement label as part of its conditioning system.

Recall that the infimum in \eqref{eq:squashed-definition} ranges over all finite-dimensional auxiliary systems $E$, without a fixed dimension bound.

\begin{corollary}[Strong monotonicity under separable instruments]\label{cor:squashed}
Let $\rho_{AB}$ be a state and let $(\cS_j)_j$ be a separable instrument from $AB$ to $A'B'$ as in \eqref{eq:separable-instrument}--\eqref{eq:coarse-completeness}. Set $p_j\coloneqq\Tr[\cS_j(\rho_{AB})]$ and $\omega^j_{A'B'}\coloneqq\cS_j(\rho_{AB})/p_j$ when $p_j>0$. Then
\begin{equation}\label{eq:strong-squashed}
\Esq(A;B)_\rho
\geq\sum_{j:p_j>0}p_j\Esq(A';B')_{\omega^j}.
\end{equation}
In particular, for a separable channel $\cS\colon AB\to A'B'$,
\begin{equation}\label{eq:channel-squashed}
\Esq(A;B)_\rho\geq\Esq(A';B')_{\cS(\rho)}.
\end{equation}
\end{corollary}

\begin{proof}
Fix an arbitrary extension $\tau_{ABE}$ of $\rho_{AB}$. In sums involving $\omega^j$ or $\tau^j$, omit outcomes with $p_j=0$. For the product-Kraus representation of $\cS_j$, define the unnormalized refined outputs
\begin{equation}\label{eq:refined-extensions}
y^{j\ell}_{A'B'E}\coloneqq
(A_{j\ell}\otimes B_{j\ell}\otimes I_E)\tau_{ABE}
(A_{j\ell}\otimes B_{j\ell}\otimes I_E)^\dagger.
\end{equation}
For each $p_j>0$, adjoin a classical register $L$ and set
\begin{equation}\label{eq:coarse-output-extension}
\tau^j_{A'B'EL}\coloneqq
\frac1{p_j}\sum_\ell y^{j\ell}_{A'B'E}\otimes\ket{\ell}\bra{\ell}_L.
\end{equation}
This is an extension of the reported output, because
\begin{equation}\label{eq:extension-marginal}
\Tr_{EL}\tau^j
=\frac1{p_j}\sum_\ell\Tr_E y^{j\ell}
=\frac{\cS_j(\rho_{AB})}{p_j}
=\omega^j_{A'B'}.
\end{equation}
Taking the trace also verifies normalization. Thus $\tau^j$ is an admissible extension in the definition of $\Esq(A';B')_{\omega^j}$. Apply Theorem~\ref{thm:cmi} to the complete refined instrument, use the classical average identity, and then use these output extensions:
\begin{align}
\frac12 I(A;B|E)_\tau
&\geq\frac12\sum_{j,\ell}\Ih(A';B'|E)_{y^{j\ell}}\label{eq:squashed-proof-refined}\\
&=\frac12\sum_jp_jI(A';B'|EL)_{\tau^j}\label{eq:squashed-proof-average}\\
&\geq\sum_jp_j\Esq(A';B')_{\omega^j}.\label{eq:squashed-proof}
\end{align}
If $p_j=0$, positivity and $\sum_\ell\Tr y^{j\ell}=p_j$ imply $y^{j\ell}=0$ for every $\ell$; including these refined outputs does not change the sum. Equation~\eqref{eq:squashed-proof-average} follows from \eqref{eq:classical-average}. The final inequality follows by using $\tau^j$ as a candidate in each infimum.

The right side depends only on $\rho_{AB}$ and the instrument. The inequality holds for every input extension $\tau_{ABE}$, so taking the infimum of the left side proves \eqref{eq:strong-squashed}. No minimizing extension is needed. Taking one reported outcome gives \eqref{eq:channel-squashed}.
\end{proof}

The auxiliary register $L$ in \eqref{eq:coarse-output-extension} is used to specify a mathematical extension. Its use does not require the physical instrument to disclose the refined outcome. This is why the refined conditional-mutual-information statement yields monotonicity for every separable instrument, including a channel with its entire outcome discarded.

\section{Secret-key distillation and agreement}\label{sec:key}
We now use separable monotonicity to bound the secret key obtained from states and channels. The additional ingredients are an estimate near private states and the known bound on the increase of squashed entanglement in one channel use. Adaptive protocols may retain memories whose dimensions grow with the number of uses. The private-state estimate controls the final error using only the key dimension, without restricting the memory dimensions.

\subsection{Private states and public separable operations}\label{sec:private-setting}
A private state of key dimension $K\geq2$ has key systems $K_A,K_B$ and auxiliary shield systems $S_A,S_B$, with the form \cite{HorodeckiEtAl2009}
\begin{equation}\label{eq:private-state}
\gamma^K_{K_AS_AK_BS_B}
=\frac1K\sum_{i,j=0}^{K-1}
\ket{ii}\bra{jj}_{K_AK_B}\otimes U_i\theta_{S_AS_B}U_j^\dagger.
\end{equation}
Here $\theta_{S_AS_B}$ is a state and each $U_i$ is a unitary on $S_AS_B$. Measuring the key systems in the displayed bases produces identical uniform outcomes independent of a system purifying $\gamma^K$.

An assistance step in the public separable model has local completely positive maps $\mathcal E_y,\mathcal F_y$ whose product maps sum to a channel. Its outcome is recorded in a classical register $Y$ also given to Eve:
\begin{equation}\label{eq:public-sep}
\mathcal S(x)=\sum_y(\mathcal E_y\otimes\mathcal F_y)(x)\otimes\ket y\bra y_Y.
\end{equation}
The public label specifies which coordination information Eve receives; the local processing environments can remain in the parties' laboratories. For state distillation, Eve initially holds a purification of the shared input state; for channel agreement, she receives every channel environment. To retain local processing environments in this model, write
\begin{equation}
\mathcal E_y(x)=\sum_a E_{ya}xE_{ya}^{\dagger},\qquad
\mathcal F_y(x)=\sum_b F_{yb}xF_{yb}^{\dagger},
\end{equation}
and set $V_y^A=\sum_a E_{ya}\otimes\ket a$ and
$V_y^B=\sum_b F_{yb}\otimes\ket b$. Their Gram operators satisfy
\begin{equation}\label{eq:public-sep-lift}
\sum_y(V_y^A)^{\dagger}V_y^A\otimes(V_y^B)^{\dagger}V_y^B
=\sum_{y,a,b}E_{ya}^{\dagger}E_{ya}\otimes F_{yb}^{\dagger}F_{yb}=I.
\end{equation}
In particular, the global map
\begin{equation}\label{eq:public-global-isometry}
W=\sum_y(V_y^A\otimes V_y^B)\otimes
\ket y_{Y_A}\ket y_{Y_B}\ket y_{Y_E}
\quad\text{satisfies}\quad W^\dagger W=I.
\end{equation}
Tracing out Eve's copy $Y_E$ gives a separable channel on the enlarged local memories. Alternatively, tracing out the added local environments and copies while retaining $Y_E$ recovers the public operation. This construction applies at every assistance step, including steps chosen using the preceding public transcript.

Retain these environments as shields and implement the final key measurements coherently. Eve still receives the public transcript and the channel environments. Pure local auxiliary systems may be appended if needed to accommodate the purifications. The resulting pure state, with the measurement records included in the shields, purifies the actual classical-key--Eve state. Uhlmann's theorem gives a nearby purification of the ideal shared-key--Eve state. For each ideal key value, the shield purifies the same Eve state, so the corresponding purifications differ by unitaries on the shield. After tracing out Eve, this is precisely the private-state form~\eqref{eq:private-state}. It specifies a comparison state, without requiring the parties to implement the shield unitaries. The key dimension and fidelity error are preserved \cite[Proposition~15.7 and Sections~20.2.2--20.2.4]{KhatriLamiWilde2026}. All shield and memory dimensions may be arbitrarily large but finite.

For states, fidelity is $F(\omega,\gamma)\coloneqq\norm{\sqrt\omega\sqrt\gamma}_1^2$ \cite{Uhlmann1976}, where $\norm{X}_1\coloneqq\Tr\sqrt{X^\dagger X}$ is the trace norm. For the classical-key output, error at most $\varepsilon$ means fidelity at least $1-\varepsilon$ to the product of an ideal uniform shared key and some state of Eve's full system, including the public transcript \cite[Eq.~(20.1.17)]{KhatriLamiWilde2026}.

Set $h_2(t)\coloneqq-t\log_2t-(1-t)\log_2(1-t)$, with the endpoint convention $0\log_2 0=0$, and
\begin{equation}\label{eq:private-correction}
s_K(\varepsilon)\coloneqq h_2(\varepsilon)+\varepsilon\log_2(K^2-1).
\end{equation}
We use the approximate-private-state estimate of George, Hirche, Nuradha, and Wilde \cite[Theorem~4.1]{GeorgeEtAlInPreparation}: for $0\le\varepsilon<1/2$,
\begin{equation}\label{eq:private-calibration}
F(\omega,\gamma^K)\geq1-\varepsilon
\quad\Longrightarrow\quad
\log_2K \leq \Esq(K_AS_A;K_BS_B)_\omega+s_K(\varepsilon).
\end{equation}
The correction depends only on the key dimension and the error, and is independent of $\dim S_A$ and $\dim S_B$.

\subsection{Distillation from states}\label{sec:state-key}
For a fixed bipartite input, separable monotonicity bounds the output entanglement, while \eqref{eq:private-calibration} converts it to a bound on key size.

\begin{corollary}[Secret key from a state]\label{cor:state-key}
Let $\rho_{AB}$ be a state, let $n\geq1$ and $K\geq2$ be integers, and let $0\le\varepsilon<1/2$. Suppose a separable channel sends $\rho_{AB}^{\otimes n}$ to $\omega_{K_AS_AK_BS_B}$ satisfying $F(\omega,\gamma^K)\geq1-\varepsilon$ for a private state as in \eqref{eq:private-state}. Then
\begin{align}
\log_2K &\leq n\Esq(A;B)_\rho+s_K(\varepsilon),\label{eq:state-key-exact}\\
\frac{\log_2K}{n} &\leq \frac{\Esq(A;B)_\rho+h_2(\varepsilon)/n}{1-2\varepsilon}
.\label{eq:state-key-rate}
\end{align}
\end{corollary}
\begin{proof}
Additivity \cite{ChristandlWinter2004}, Corollary~\ref{cor:squashed}, and the private-state estimate imply
\begin{align}
n\Esq(A;B)_\rho
&=\Esq(A^n;B^n)_{\rho^{\otimes n}}\label{eq:state-key-proof-additivity}\\
&\geq\Esq(K_AS_A;K_BS_B)_\omega\label{eq:state-key-proof-monotonicity}\\
&\geq\log_2K-s_K(\varepsilon).\label{eq:state-key-proof}
\end{align}
This proves \eqref{eq:state-key-exact}. Since $2\log_2K\geq\log_2(K^2-1)$, it also gives
\begin{align}
n\Esq(A;B)_\rho+h_2(\varepsilon)
&\geq\log_2K-\varepsilon\log_2(K^2-1)\label{eq:state-key-rearrange}\\
&\geq(1-2\varepsilon)\log_2K.\label{eq:state-key-positive-factor}
\end{align}
Division by $n(1-2\varepsilon)>0$ proves \eqref{eq:state-key-rate}.
\end{proof}

Define $\KDsep(\rho)$ as the supremum of achievable rates $\liminf_{n\to\infty}(\log_2K_n)/n$ for these protocols with $\varepsilon_n\to0$. The trivial key dimension $K_n=1$ contributes zero. For sufficiently large $n$, the denominator $1-2\varepsilon_n$ in \eqref{eq:state-key-rate} is positive and tends to one, while $h_2(\varepsilon_n)/n$ tends to zero. Thus the upper limit of every such sequence of rates is at most $\Esq(A;B)_\rho$, and
\begin{equation}\label{eq:state-key-asymptotic}
\KDsep(\rho_{AB})\leq \Esq(A;B)_\rho.
\end{equation}

\subsection{Secret key agreement over a channel}\label{sec:channel-key}
For a channel $\mathcal N\colon C\to D$, its squashed entanglement is defined as \cite{TakeokaGuhaWilde2014}
\begin{equation}\label{eq:channel-esq-definition}
\Esq(\mathcal N)\coloneqq
\sup\left\{\Esq(R;D)_{(\id_R\otimes\mathcal N)(\psi)}:
\psi_{RC}\text{ pure},\ R\simeq C\right\}.
\end{equation}
The known amortization inequality bounds the increase in one use, even when the parties already share entanglement. For an arbitrary input $\eta_{ACB}$ and $\zeta_{ADB}\coloneqq(\id_{AB}\otimes\mathcal N)(\eta)$, it states that
\begin{equation}\label{eq:channel-amortization}
\Esq(A;DB)_\zeta \leq \Esq(AC;B)_\eta+\Esq(\mathcal N).
\end{equation}
Here Alice holds $AC$ before the use and $A$ afterward; Bob holds $B$ before the use and $DB$ afterward. Equation~\eqref{eq:channel-amortization} follows from \cite[Theorem~7]{TakeokaGuhaWilde2014}; see also \cite[Section~2.1]{KaurWilde2018} for this formulation.

\begin{corollary}[Secret key from a channel]\label{cor:channel-key}
Let $\mathcal N\colon C\to D$ be a channel, let $n\geq1$ and $K\geq2$ be integers, and let $0\le\varepsilon<1/2$. Consider an adaptive protocol with $n$ uses of $\mathcal N$ and public separable assistance, starting from a separable shared state whose purification is held by Eve. Suppose its equivalent private-state protocol produces $\omega_{K_AS_AK_BS_B}$ with $F(\omega,\gamma^K)\geq1-\varepsilon$. Then
\begin{align}
\log_2K &\leq n\Esq(\mathcal N)+s_K(\varepsilon),\label{eq:channel-key-exact}\\
\frac{\log_2K}{n} 
&\leq \frac{\Esq(\mathcal N)+h_2(\varepsilon)/n}{1-2\varepsilon}.\label{eq:channel-key-rate}
\end{align}
\end{corollary}
\begin{proof}
Work with the equivalent separable private-state protocol. Let $e_i$ be the squashed entanglement of the unconditioned state of the parties' full memories, including local transcript copies, just after channel use $i$; set $e_0=0$. Before the first use the shared state is separable. Between uses, Corollary~\ref{cor:squashed} bounds the entanglement of the next input by $e_{i-1}$. Applying \eqref{eq:channel-amortization} therefore gives $e_{i-1}+\Esq(\mathcal N)\geq e_i$. Induction and monotonicity of the final separable processing yield
\begin{equation}\label{eq:channel-telescope}
n\Esq(\mathcal N)\geq e_n\geq\Esq(K_AS_A;K_BS_B)_\omega.
\end{equation}
Combine this with \eqref{eq:private-calibration} to obtain \eqref{eq:channel-key-exact}, and rearrange as in Corollary~\ref{cor:state-key} to obtain \eqref{eq:channel-key-rate}.
\end{proof}

Let $\Psep(\mathcal N)$ be the supremum of achievable rates $\liminf_{n\to\infty}(\log_2K_n)/n$ for these adaptive protocols with $\varepsilon_n\to0$, allowing $K_n=1$ for zero rate. Taking the vanishing-error limit in \eqref{eq:channel-key-rate}, as in the state case, gives
\begin{equation}\label{eq:channel-key-asymptotic}
\Psep(\mathcal N)\leq \Esq(\mathcal N).
\end{equation}
These converses extend the known bounds under local operations and public communication for states \cite[Proposition~4.19]{Christandl2006} and channels \cite[Theorem~12]{TakeokaGuhaWilde2014} to public separable assistance. They exclude vanishing error above the stated rates; they do not assert a strong converse.

\section{Catalytic state conversion}\label{sec:catalysis}
A catalyst is an auxiliary shared state that is borrowed for a conversion and returned afterward. We allow correlations between the output and the returned catalyst, while requiring its marginal state to be recovered exactly. Additivity and strong superadditivity make squashed entanglement suitable for this setting. For local operations and classical communication, the constraint was proved by Kondra, Datta, and Streltsov \cite[Theorem~2]{KondraDattaStreltsov2021}; a general formulation appears in \cite[Lemma~S5 and Corollary~S8]{LamiRegulaStreltsov2024}. Corollary~\ref{cor:squashed} extends the constraint to separable operations.

\begin{corollary}[Exactly returned catalysts]\label{cor:catalytic}
Let $\rho_{AB}$ and $\kappa_{C_AC_B}$ be states. Suppose a separable channel across $AC_A;BC_B$ transforms their product into $\Omega_{A'B'C_AC_B}$, such that
\begin{align}
\Omega_{A'B'}&=\sigma_{A'B'},\label{eq:catalyst-marginals}\\
\Omega_{C_AC_B}&=\kappa_{C_AC_B}.\label{eq:catalyst-return}
\end{align}
Then
\begin{equation}\label{eq:catalytic-monotonicity}
\Esq(A';B')_\sigma\leq \Esq(A;B)_\rho.
\end{equation}
The joint output need not equal $\sigma_{A'B'}\otimes\kappa_{C_AC_B}$.
\end{corollary}
\begin{proof}
Additivity on the product input, separable monotonicity, and strong superadditivity \cite{ChristandlWinter2004} give, respectively,
\begin{align}
\Esq(A;B)_\rho+\Esq(C_A;C_B)_\kappa
&=\Esq(AC_A;BC_B)_{\rho\otimes\kappa}\label{eq:catalyst-product}\\
&\geq\Esq(A'C_A;B'C_B)_\Omega\label{eq:catalyst-separable}\\
&\geq\Esq(A';B')_\sigma+\Esq(C_A;C_B)_\kappa.\label{eq:catalyst-cancellation}
\end{align}
The same finite catalyst contribution appears on both sides because its marginal is returned exactly. Subtracting it proves \eqref{eq:catalytic-monotonicity}.
\end{proof}

For separable private-state distillation with such a catalyst, suppose that the target key and shield systems are separate from the returned catalyst. Corollary~\ref{cor:catalytic}, applied to $\rho^{\otimes n}$ and the target marginal $\omega$, bounds its squashed entanglement by $n\Esq(A;B)_\rho$. Applying \eqref{eq:private-calibration} gives the finite-error bounds \eqref{eq:state-key-exact}--\eqref{eq:state-key-rate} and their vanishing-error consequence \eqref{eq:state-key-asymptotic}. The catalyst may depend on $n$ and may have arbitrarily large finite dimension, provided that it is initially independent of the input and its marginal is returned exactly.

\section{Conditional entanglement of mutual information}\label{sec:cemi}
We next prove an unrestricted result for any finite number of parties. Conditional entanglement of mutual information uses a separate auxiliary system for each party. This local organization makes it possible to compare an extension with the product of its local marginals, while allowing arbitrary correlations among the auxiliary systems. The resulting inequality holds for every extension before taking the defining infimum. We give a direct relative-entropy proof by decomposing the decrease into nonnegative data-processing gaps.

\subsection{Definition and strong monotonicity}\label{cemi:definition-section}
Write $A=A_1\cdots A_m$ and $E=E_1\cdots E_m$, where $m\geq2$. The systems $E_i$ are distinct tensor factors and may be arbitrarily correlated quantum systems. For a state $\eta_{X_1\cdots X_m}$, the total correlation is defined as
\begin{equation}\label{cemi:tc}
\TC_m(X_1;\ldots;X_m)_\eta
\coloneqq\sum_{i=1}^m H(X_i)_\eta-H(X_1\cdots X_m)_\eta.
\end{equation}
For an extension $\omega_{AE}$, its information increment is defined as
\begin{align}
J_m(\omega)&\coloneqq
\TC_m(A_1E_1;\ldots;A_mE_m)_\omega-\TC_m(E_1;\ldots;E_m)_\omega\label{cemi:increment}\\
&=\sum_{i=1}^m H(A_i|E_i)_\omega-H(A|E)_\omega.\label{cemi:increment-conditional}
\end{align}
This is the extra total correlation obtained by including each physical system with its own auxiliary system. The increment is nonnegative: discarding the physical shares is data processing for the relative-entropy representation in~\eqref{cemi:input-relative-gap} below.
Conditional entanglement of mutual information (CEMI) is defined as~\cite{YangHorodeckiWang2008}
\begin{equation}\label{cemi:cemi}
\EI(A_1;\ldots;A_m)_\rho
\coloneqq\frac12\inf_{\omega_{AE}:\Tr_E\omega=\rho_A}J_m(\omega).
\end{equation}
The infimum ranges over finite auxiliary dimensions without a common bound. No minimizing extension is assumed.

Two elementary cases explain the normalization and meaning of the measure. If $\rho_A=\sum_z p_z\rho^z_{A_1}\otimes\cdots\otimes\rho^z_{A_m}$ is fully separable, record the classical label $z$ in every auxiliary $E_i$. The total correlations before and after discarding the physical systems are both $(m-1)H(p)$, so $\EI(\rho)=0$. If the physical state $\psi_A$ is pure, every extension factors as $\psi_A\otimes\tau_E$. The auxiliary contributions cancel, giving
\begin{equation}\label{cemi:pure-state}
\EI(A_1;\ldots;A_m)_\psi=\frac12\sum_{i=1}^m H(A_i)_\psi.
\end{equation}
Thus $\EI$ equals the entropy of entanglement for bipartite pure states and equals $\frac m2\log_2K$ for the $m$-party state $K^{-1/2}\sum_{a=0}^{K-1}\ket a^{\otimes m}$.

For a positive semidefinite operator $x$, set $J_{m,\mathrm h}(x)\coloneqq(\Tr x)J_m(x/\Tr x)$ when $x\ne0$, and set $J_{m,\mathrm h}(0)=0$. The same convention defines $E_{I,\mathrm h}$. The entropy expression in~\eqref{cemi:increment-conditional} shows that $J_{m,\mathrm h}$ is continuous in fixed finite dimensions: its trace-scaling terms cancel.

\Needspace{11\baselineskip}
\begin{theorem}[Multipartite CEMI increment]\label{thm:cemi-extension}
Let $\omega_{A_1E_1\cdots A_mE_m}$ be any state. Let $(M_k)_k$ be a finite family of product Kraus operators, with
\begin{equation}\label{cemi:subcomplete}
M_k=\bigotimes_{i=1}^m K_{k,i},\qquad
K_{k,i}:A_i\to B_i,\qquad
\sum_k M_k^\dagger M_k\leq I_A.
\end{equation}
The operators act as the identity on $E$. Define $x^k_{BE}\coloneqq(M_k\otimes I_E)\omega(M_k^\dagger\otimes I_E)$. Then
\begin{equation}\label{cemi:extension-monotonicity}
J_m(\omega)\geq\sum_k J_{m,\mathrm h}(x^k).
\end{equation}
\end{theorem}

\Needspace{14\baselineskip}
\begin{corollary}[Strong monotonicity of multipartite CEMI]\label{cor:cemi}
For every finite-dimensional state $\rho_A$ and every finite family of fully separable completely positive transformations $(\mathcal S_j)_j$ whose sum is trace nonincreasing,
\begin{equation}\label{cemi:cemi-monotonicity}
\EI(A_1;\ldots;A_m)_\rho
\geq\sum_j E_{I,\mathrm h}(B_1;\ldots;B_m)_{\mathcal S_j(\rho)}.
\end{equation}
In particular, this holds for every fully separable instrument and channel, including combined or discarded outcomes and finite adaptive compositions. No commutation condition, classicality condition, or separable completion of~\eqref{cemi:subcomplete} is required. For a single successful outcome of probability $p_{\mathrm s}$, the statement is $\EI(\rho)\geq p_{\mathrm s}\EI(\rho^{\mathrm s})$; normalization after postselection can increase the value.
\end{corollary}

\subsection{A product-reference proof}\label{cemi:direct-section}
The central idea is to use the product of the local extended marginals as a reference. Product Kraus operators preserve its product form in each refined outcome. Completeness preserves the average auxiliary marginal for both the actual input and the reference. These two facts produce three types of nonnegative data-processing gaps.

We use the homogeneous extension of Umegaki relative entropy~\cite{Umegaki1962}
\begin{equation}\label{cemi:relative}
D(x\Vert y)\coloneqq\Tr[x(\log_2x-\log_2y)]
\end{equation}
when $\supp x\subseteq\supp y$, with the usual support convention and $D(0\Vert y)=0$. It need not be nonnegative when the traces differ. Data processing under trace-preserving channels, joint convexity, and joint homogeneity remain valid~\cite[Sections~11.8--11.9]{Wilde2017}. For example, if $a=\Tr x>0$ and $b=\Tr y>0$, then $D(x\Vert y)=aD(x/a\Vert y/b)+a\log_2(a/b)$; a trace-preserving channel preserves $a,b$, so normalized data processing gives the unnormalized form. The data-processing \emph{difference} is nonnegative even for unequal traces. We will also use
\begin{align}
D\!\left(\eta_{X_1\cdots X_m}\middle\Vert\bigotimes_i\alpha_i\right)
&=\TC_m(X_1;\ldots;X_m)_\eta+\sum_iD(\eta_{X_i}\Vert\alpha_i),\label{cemi:product-expansion}\\
D\!\left(\bigoplus_k p_k\eta^k\middle\Vert\bigoplus_k q_k\zeta^k\right)
&=D(p\Vert q)+\sum_kp_kD(\eta^k\Vert\zeta^k),\label{cemi:block-expansion}
\end{align}
where the states in these two formulas are normalized. Both identities follow by expanding the logarithm of a tensor product or a block diagonal operator.

\begin{proof}[Proof of Theorem~\ref{thm:cemi-extension}]
First suppose that equality holds in~\eqref{cemi:subcomplete}. Set
\begin{equation}\label{cemi:reference}
\sigma_{AE}\coloneqq\bigotimes_{i=1}^m\omega_{A_iE_i}.
\end{equation}
The flagged actual and reference outputs are
\begin{align}
\Omega_{BEK}&\coloneqq\bigoplus_kp_k\omega^k_{BE},\label{cemi:actual-output}\\
\Sigma_{BEK}&\coloneqq\bigoplus_kq_k\alpha^k_{BE},\qquad
\alpha^k_{BE}=\bigotimes_i\alpha_i^k.\label{cemi:reference-output}
\end{align}
Here $p_k=\Tr x^k$ and $\omega^k=x^k/p_k$ for $p_k>0$. Each $\alpha_i^k$ is a state on $B_iE_i$, obtained by applying $K_{k,i}\otimes I_{E_i}$ to $\omega_{A_iE_i}$ and normalizing, and $q_k$ is the product of the local normalization constants. The reference factor $\alpha_i^k$ generally differs from the actual output marginal $\omega^k_{B_iE_i}$, because conditioning on the other parties' outcomes can change that marginal. Normalized reference factors are needed only when $q_k>0$; sums involving normalized actual output states omit $p_k=0$. The direct sums represent the common classical flag $K$.

All relative entropies below are finite on their supports. Indeed,
\begin{equation}\label{cemi:domination}
\supp\omega\subseteq\bigotimes_i\supp\omega_{A_iE_i},
\qquad \omega\leq c\sigma
\end{equation}
for some finite $c$. The support inclusion follows because a zero local marginal on a subspace forces the positive joint state to vanish there. On the product of the marginal supports, $\sigma$ is positive definite, giving the second assertion. Applying a completely positive transformation gives $\Omega\leq c\Sigma$ and the corresponding marginal inequalities. Thus $p_k>0$ implies $q_k>0$.

Forgetting the outcome of a complete operation on $A$ leaves every auxiliary marginal unchanged. In particular,
\begin{equation}\label{cemi:unchanged-aux}
\Omega_E=\omega_E,\qquad \Sigma_E=\sigma_E=\bigotimes_i\omega_{E_i}.
\end{equation}
The conditional auxiliary states can change; only their average is unchanged. Define
\begin{align}
d_{\mathrm f}&\coloneqq D(\omega\Vert\sigma)-D(\Omega\Vert\Sigma)\geq0,\label{cemi:gap-full}\\
d_{\mathrm a}&\coloneqq D(\Omega_{EK}\Vert\Sigma_{EK})-D(\omega_E\Vert\sigma_E)\geq0,\label{cemi:gap-aux}\\
d_{i,k}&\coloneqq D(\omega^k_{B_iE_i}\Vert\alpha_i^k)
-D(\omega^k_{E_i}\Vert\alpha^k_{i,E_i})\geq0.\label{cemi:gap-local}
\end{align}
The first inequality uses the flagged instrument. The second uses the channel that discards $K$ and~\eqref{cemi:unchanged-aux}. The third discards $B_i$.

Apply~\eqref{cemi:product-expansion} and~\eqref{cemi:block-expansion} before and after tracing out the physical outputs:
\begin{align}
D(\Omega\Vert\Sigma)
&=D(p\Vert q)+\sum_kp_k\left[\TC_m(B_1E_1;\ldots;B_mE_m)_{\omega^k}
+\sum_iD(\omega^k_{B_iE_i}\Vert\alpha_i^k)\right],\label{cemi:full-expansion}\\
D(\Omega_{EK}\Vert\Sigma_{EK})
&=D(p\Vert q)+\sum_kp_k\left[\TC_m(E_1;\ldots;E_m)_{\omega^k}
+\sum_iD(\omega^k_{E_i}\Vert\alpha^k_{i,E_i})\right].\label{cemi:aux-expansion}
\end{align}
The same classical relative entropy $D(p\Vert q)$ occurs in both lines. Subtracting cancels it. At input, the reference in~\eqref{cemi:reference} gives
\begin{equation}\label{cemi:input-relative-gap}
J_m(\omega)=D(\omega\Vert\sigma)-D(\omega_E\Vert\sigma_E).
\end{equation}
Consequently,
\begin{equation}\label{cemi:exact-deficit}
J_m(\omega)-\sum_kp_kJ_m(\omega^k)
=d_{\mathrm f}+d_{\mathrm a}+\sum_{k,i}p_kd_{i,k}\geq0.
\end{equation}
This proves Theorem~\ref{thm:cemi-extension} for complete refined instruments. Every term on the right has its own data-processing justification; an inequality has not been obtained by subtracting two independently valid monotonicity inequalities.

\medskip\noindent\emph{Incomplete families.}
For the general condition~\eqref{cemi:subcomplete}, complete the physical channel with the single operator
\begin{equation}\label{cemi:failure}
M_0\coloneqq\sqrt{I_A-\sum_kM_k^\dagger M_k}.
\end{equation}
The failure operator need not be a product operator. If its output space differs from that of a successful outcome, give it its own sector in the flagged direct sum. The completed channel is used only to apply data processing to the actual and reference states.

Define $x^0=M_0\omega M_0^\dagger$ and $y^0=M_0\sigma M_0^\dagger$, with identities on $E$ understood. Its contribution to the difference of the two flagged relative entropies is
\begin{equation}\label{cemi:failure-gap}
g_0\coloneqq D(x^0\Vert y^0)-D(x^0_E\Vert y^0_E)\geq0.
\end{equation}
Data processing under the partial trace proves the inequality without any factorization of $y^0$. Repeating the calculation of~\eqref{cemi:exact-deficit}, the successful outcomes contribute exactly the same local gaps, while the failure contributes $g_0$. Hence
\begin{equation}\label{cemi:incomplete-deficit}
J_m(\omega)-\sum_{k\ne0}p_kJ_m(\omega^k)
=d_{\mathrm f}+d_{\mathrm a}+\sum_{k\ne0,i}p_kd_{i,k}+g_0\geq0.
\end{equation}
Here $d_{\mathrm f}$ and $d_{\mathrm a}$ are computed for the completed flagged channel, including failure. This completes the proof of Theorem~\ref{thm:cemi-extension}. It bounds the total probability-weighted successful contribution, without asserting that the normalized successful state has a smaller value.

\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:cemi}]
We record the hidden refinement in the auxiliary systems. Write each reported separable operation as a sum of product Kraus operations indexed by $(j,\ell)$. For any input extension $\omega$, let $p_{j\ell}\omega^{j\ell}$ be its refined outputs and set $p_j=\sum_\ell p_{j\ell}$. For $p_j>0$, define
\begin{equation}\label{cemi:coarse-extension}
\tau^j\coloneqq\sum_\ell\frac{p_{j\ell}}{p_j}\,
\omega^{j\ell}_{BE}\otimes\bigotimes_{i=1}^m\ket{\ell}\bra{\ell}_{L_i}.
\end{equation}
This is an extension of the reported physical output, with local auxiliaries $E_iL_i$. The labels $L_i$ are mathematical extension registers; the actual protocol need not reveal them.

Let $r_\ell=p_{j\ell}/p_j$. The classical flags give the identities
\begin{align}
\TC_m(B_1E_1L_1;\ldots;B_mE_mL_m)_{\tau^j}
&=(m-1)H(r)+\sum_\ell r_\ell\TC_m(B_1E_1;\ldots;B_mE_m)_{\omega^{j\ell}},\label{cemi:flag-full}\\
\TC_m(E_1L_1;\ldots;E_mL_m)_{\tau^j}
&=(m-1)H(r)+\sum_\ell r_\ell\TC_m(E_1;\ldots;E_m)_{\omega^{j\ell}}.\label{cemi:flag-aux}
\end{align}
The flag entropies cancel. Therefore, for every input extension,
\begin{align}
\frac12J_m(\omega)
&\geq\frac12\sum_{j,\ell}p_{j\ell}J_m(\omega^{j\ell})\label{cemi:infimum-first}\\
&=\frac12\sum_{j:p_j>0}p_jJ_m(\tau^j)\label{cemi:infimum-flags}\\
&\geq\sum_{j:p_j>0}p_j\EI(B_1;\ldots;B_m)_{\mathcal S_j(\rho)/p_j}.\label{cemi:infimum-last}
\end{align}
The right side is independent of the input extension. Taking the infimum over input extensions proves~\eqref{cemi:cemi-monotonicity}. Zero-probability outcomes vanish by positivity. Neither attainment nor an interchange of an infimum and an outcome sum is used.
\end{proof}

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[>=Latex,font=\small,
 pair/.style={draw=retain,fill=pale,rounded corners=2pt,minimum width=4.7cm,minimum height=1cm,align=center}]
\node[pair] (input) at (0,2.3) {$\omega_{AE},\quad\sigma_{AE}=\bigotimes_i\omega_{A_iE_i}$};
\node[pair] (output) at (7.0,2.3) {$\Omega_{BEK},\quad\Sigma_{BEK}$};
\node[pair] (auxin) at (0,0) {$\omega_E,\quad\sigma_E=\bigotimes_i\omega_{E_i}$};
\node[pair] (auxout) at (7.0,0) {$\Omega_{EK},\quad\Sigma_{EK}$};
\draw[->,thick,retain] (input) -- node[above,align=center] {flagged instrument\\$d_{\mathrm f}\geq0$} (output);
\draw[->,thick,retain] (output) -- node[right] {$\Tr_B$} (auxout);
\draw[->,thick,retain] (input) -- node[left] {$\Tr_A$} (auxin);
\draw[->,thick,retain] (auxout) -- node[below,align=center] {forget $K$\\$d_{\mathrm a}\geq0$} (auxin);
\end{tikzpicture}
\caption{The two data-processing gaps in the product-reference proof. Each box contains an actual state and its reference. The complete product-Kraus instrument acts on the physical systems and retains its outcome $K$. Forgetting that outcome after tracing out the physical outputs restores the original auxiliary states, which explains the direction of the lower arrow. Within each refined outcome, the reference is a product across the local extended systems. The additional local partial-trace gaps $d_{i,k}$ then give the exact deficit in \eqref{cemi:exact-deficit}.}
\label{fig:cemi-gaps}
\end{figure}

\subsection{Additivity and exactly returned catalysts}\label{cemi:catalysts-section}
The unrestricted instrument theorem combines with the additive properties of CEMI to constrain catalytic transformations. We recall the relevant entropy argument so that the role of correlations with the returned catalyst is explicit.

\begin{lemma}[Strong superadditivity and additivity]\label{lem:cemi-additivity}
For every finite-dimensional state $\eta_{A_1C_1\cdots A_mC_m}$,
\begin{equation}\label{cemi:superadditivity}
\EI(A_1C_1;\ldots;A_mC_m)_\eta
\geq\EI(A_1;\ldots;A_m)_{\eta_A}+\EI(C_1;\ldots;C_m)_{\eta_C}.
\end{equation}
Equality holds for a product input $\eta=\rho_A\otimes\kappa_C$~\cite{YangHorodeckiWang2008}.
\end{lemma}
\begin{proof}
For any extension $\zeta_{ACE}$, insert the intermediate total correlation of the systems $C_iE_i$:
\begin{align}
J_m(\zeta)
&=\TC_m(A_1C_1E_1;\ldots;A_mC_mE_m)_\zeta-\TC_m(E_1;\ldots;E_m)_\zeta\label{cemi:telescope-start}\\
&=\big[\TC_m(A_1C_1E_1;\ldots;A_mC_mE_m)_\zeta
       -\TC_m(C_1E_1;\ldots;C_mE_m)_\zeta\big]\notag\\
&\quad+\big[\TC_m(C_1E_1;\ldots;C_mE_m)_\zeta
       -\TC_m(E_1;\ldots;E_m)_\zeta\big].\label{cemi:telescope-split}
\end{align}
Here $J_m$ is evaluated with physical shares $A_iC_i$ and auxiliaries $E_i$. The first bracket is an admissible increment for $\eta_A$, with auxiliaries $C_iE_i$, and the second is an admissible increment for $\eta_C$, with auxiliaries $E_i$. Dividing by two and taking the input infimum proves \eqref{cemi:superadditivity}. For a product input, choose extensions approaching the separate infima and take their tensor product. Entropy additivity makes its increment the sum of the two increments, giving the reverse inequality. No minimizing extensions are required.
\end{proof}

\begin{corollary}[CEMI under exact catalytic conversion]\label{cor:cemi-catalytic}
Let a fully separable channel across the laboratories $A_iC_i$ transform $\rho_A\otimes\kappa_C$ into $\eta_{BC}$, with $\eta_C=\kappa_C$. All systems are finite dimensional. Then
\begin{equation}\label{cemi:catalytic-monotonicity}
\EI(A_1;\ldots;A_m)_\rho\geq\EI(B_1;\ldots;B_m)_{\eta_B}.
\end{equation}
The target and returned catalyst may be correlated, and no commutation condition is imposed on the instrument effects.
\end{corollary}
\begin{proof}
Corollary~\ref{cor:cemi} and Lemma~\ref{lem:cemi-additivity} give
\begin{align}
\EI(\rho)+\EI(\kappa)
&\geq\EI(B_1C_1;\ldots;B_mC_m)_\eta\label{cemi:catalyst-conversion}\\
&\geq\EI(B_1;\ldots;B_m)_{\eta_B}+\EI(\kappa).\label{cemi:catalyst-return}
\end{align}
Cancel the finite catalyst term. The initial independence and exact return are the assumptions that permit this cancellation.
\end{proof}
The conference-key consequence is developed in Section~\ref{multi:applications}, after the multipartite private-state definition and its normalization have been introduced.

\section{Multipartite conditional information}\label{multi:section}
We now turn to the two conditional correlation quantities underlying ordinary multipartite squashed entanglement. As in Section~\ref{sec:cemi}, there are any finite number $m\geq2$ of parties. Here a single common auxiliary system supplies the conditioning information. The main theorem applies to arbitrary quantum inputs when all but at most two local effect families commute.  Its proof first treats inputs with classical registers at
all but two parties, and then controls the information lost by
dephasing those registers.  Throughout this section, all systems and
outcome sets are finite; the auxiliary quantum system is untouched.

\subsection{The quantities and the two restrictions}\label{multi:scope}
For $S\subseteq[m]$, let $A_S$ contain the systems indexed by $S$.
Write $A_{[m]}=A_1\cdots A_m$, $A_{-i}=A_{[m]\setminus\{i\}}$,
$A_{<i}=A_1\cdots A_{i-1}$, and $A_{>i}=A_{i+1}\cdots A_m$.
Total correlation and dual total correlation have classical antecedents in Watanabe~\cite{Watanabe1960} and Han~\cite{Han1975,Han1978}, respectively. Their quantum versions were studied as secrecy monotones by Cerf, Massar, and Schneider~\cite{CerfMassarSchneider2002}, and their conditional versions were developed in~\cite{YangEtAl2009,AvisHaydenSavov2008}. Following the presentation in~\cite[Section~VII.A]{DavisShirokovWilde2018}, the conditional total correlation and conditional dual total correlation are defined as
\begin{align}
 C_m(A_1;\ldots;A_m|E)_\rho
 &\coloneqq\sum_{i=1}^mH(A_iE)_\rho-H(A_{[m]}E)_\rho
                  -(m-1)H(E)_\rho,\label{multi:C}\\
 D_m(A_1;\ldots;A_m|E)_\rho
 &\coloneqq\sum_{i=1}^mH(A_{-i}E)_\rho-(m-1)H(A_{[m]}E)_\rho
                  -H(E)_\rho.\label{multi:D}
\end{align}
Both reduce to conditional mutual information at $m=2$.
For three identical uniform classical $K$-valued registers and trivial
$E$, the definitions give $C_3=2\log_2K$ and $D_3=\log_2K$.
For the pure state $\ket{\mathrm{GHZ}_K}=K^{-1/2}\sum_{a=0}^{K-1}\ket{aaa}$,
they instead give $C_3=D_3=3\log_2K$: the full entropy is zero,
while every one-party and two-party marginal has entropy $\log_2K$.
Their chain rules are
\begin{equation}\label{multi:chains}
 C_m=\sum_{i=2}^m I(A_i;A_{<i}|E),\qquad
 D_m=\sum_{i=2}^m I(A_i;A_{<i}|A_{>i}E).
\end{equation}
These identities follow by expanding the entropies and telescoping.
They prove nonnegativity.  Placing a processed party first makes it
part of an unconditioned endpoint in every term; Lemma~\ref{lem:local}
therefore proves selective local monotonicity for both quantities.
For $J\in\{C_m,D_m\}$, set $J_{\mathrm h}(x)=(\Tr x)J(x/\Tr x)$
when $x\neq0$, and $J_{\mathrm h}(0)=0$.  A classical conditioning
register gives the average of the corresponding conditional values,
as in \eqref{eq:classical-average}.  All quantities here are in bits.

Davis, Shirokov, and Wilde proved the following purification duality~\cite[Theorem~6]{DavisShirokovWilde2018}: if $\psi_{A_{[m]}EF}$ is pure, then
\begin{equation}\label{multi:duality}
 C_m(A_1;\ldots;A_m|E)_\psi
   =D_m(A_1;\ldots;A_m|F)_\psi.
\end{equation}
Indeed, purity gives $H(A_iE)_\psi=H(A_{-i}F)_\psi$, $H(A_{[m]}E)_\psi=H(F)_\psi$, and $H(E)_\psi=H(A_{[m]}F)_\psi$. Substituting these entropy complements into~\eqref{multi:C} yields~\eqref{multi:D} with conditioning system $F$.

Consider a refined fully separable instrument with
\begin{equation}\label{multi:complete}
 M_k=\bigotimes_{i=1}^mK_{ki},\qquad
 P_{ki}=K_{ki}^{\dagger}K_{ki},\qquad
 \sum_k\bigotimes_{i=1}^mP_{ki}=I_{A_{[m]}}.
\end{equation}
Let $x^k=(M_k\otimes I_E)\rho(M_k\otimes I_E)^{\dagger}$,
$p_k=\Tr x^k$, and $\rho^k=x^k/p_k$ when $p_k>0$.
The complete label $k$ is retained in the following averages.

\begin{theorem}[Commuting effects at all but two parties]
\label{thm:multi-effects}
Suppose that, at each party in a set $S\subseteq[m]$ with
$|S|\geq m-2$, the effects $\{P_{ki}\}_k$ commute pairwise.
For every input $\rho_{A_{[m]}E}$ and either $J=C_m$ or $J=D_m$,
\begin{equation}\label{multi:monotonicity}
 J(A_1;\ldots;A_m|E)_\rho
 \geq\sum_{k:p_k>0}p_kJ(A'_1;\ldots;A'_m|E)_{\rho^k}.
\end{equation}
The input, the conditioning system, and the output spaces are
otherwise arbitrary.
\end{theorem}

Commutation is required within each local family across the full
product-Kraus refinement, with the same set $S$ for every outcome
of this step. The Kraus operators themselves need not
commute, and outcome-dependent output isometries are allowed.  This
is a sufficient condition, independent of the input restriction below.

For example, consider three parties $A,B,C$ and effects
$P_k\otimes Q_k\otimes\sum_z c_k(z)\ket z\bra z_C$, where $c_k(z)\geq0$.
Completeness is equivalent to
\begin{equation}\label{multi:three-party-example}
\sum_k c_k(z)P_k\otimes Q_k=I_{AB}\qquad\text{for every }z.
\end{equation}
The families on $A$ and $B$ may be noncommuting. The theorem applies
even when the input has coherences between different values of $z$,
including entanglement of $C$ with the other systems. The common
basis constrains the effects, without requiring a measurement in
that basis or a classical input at $C$.

\Needspace{12\baselineskip}
\begin{theorem}[At most two quantum input parties]
\label{thm:multi-hybrid}
Suppose that, after relabeling parties, the full input is
\begin{equation}\label{multi:hybrid-state}
 \rho_{AX_2\cdots X_{m-1}BE}
   =\sum_{\mathbf x}|\mathbf x\rangle\!\langle\mathbf x|
                         _{X_2\cdots X_{m-1}}
                 \otimes\tau^{\mathbf x}_{ABE},
 \qquad \sum_{\mathbf x}\Tr\tau^{\mathbf x}=1.
\end{equation}
Then every complete refined fully separable instrument satisfies
\eqref{multi:monotonicity} for both $C_m$ and $D_m$.
The systems $A,B,E$ are arbitrary quantum systems, and every party
may have a quantum output.  Trivial endpoint dimensions include
inputs with fewer than two quantum parties.
\end{theorem}

The classical registers in \eqref{multi:hybrid-state} are classical
jointly with the remaining systems.  Diagonality of their individual
marginals would not suffice.  Appendix~\ref{app:hybrid-proof} proves
the theorem: an arbitrary-reference version of the rectangle bound
and a pinched recovery estimate give the $C_m$ inequality; the
$D_m$ inequality follows by conditioning the chain rule on its
classical tails.  The latter argument is needed because purification
need not preserve \eqref{multi:hybrid-state}.

Renner and Maurer's classical theorem gives the corresponding
total-correlation inequality for any number of inputs under
multiplicative channels \cite[Theorem~4.3 of the extended version]{RennerMaurer2002}.
Theorem~\ref{thm:multi-hybrid} allows quantum side information,
two quantum input parties, and quantum outputs.

\begin{center}
\begin{minipage}{\linewidth}
\centering
\small
\renewcommand{\arraystretch}{1.13}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.28\linewidth}>{\raggedright\arraybackslash}p{0.39\linewidth}>{\raggedright\arraybackslash}p{0.25\linewidth}@{}}
\toprule
Input & Instrument condition & Conclusion\\
\midrule
Arbitrary quantum input
& Arbitrary fully separable instrument
& $\EI$ strongly monotone; \mbox{Corollary~\ref{cor:cemi}}\\[3pt]
Arbitrary quantum input and $E$
& Commuting effect families at all but at most two parties
& $C_m$ and $D_m$ monotone; \mbox{Theorem~\ref{thm:multi-effects}}\\[3pt]
At most two quantum input parties; quantum $E$
& Arbitrary complete refinement
& $C_m$ and $D_m$ monotone; \mbox{Theorem~\ref{thm:multi-hybrid}}\\[3pt]
At most two quantum parties in the input marginal
& Arbitrary separable instrument
& $\Esq$ strongly monotone; \eqref{multi:hybrid-reduction}\\[3pt]
Arbitrary acted-on input; classical $E$
& Arbitrary complete refinement
& $C_m$ monotone; \mbox{Lemma~\ref{multi:classical-E}}\\[3pt]
Arbitrary quantum input and $E$
& Arbitrary complete refinement
& $C_m+D_m$ monotone; \mbox{Corollary~\ref{multi:sum-corollary}}\\[3pt]
Arbitrary input state
& Finite adaptive composition of steps satisfying the commuting-effects condition
& $\Esq$ strongly monotone; \mbox{Corollary~\ref{multi:squashed-corollary}}\\[3pt]
Arbitrary mixed input, $m\geq3$
& Unrestricted fully separable instrument
& Strong monotonicity of $\Esq$ remains open\\
\bottomrule
\end{tabular}
\captionsetup{hypcap=false}
\captionof{table}{Scope of the multipartite results. The table considers complete fully separable instruments; Corollary~\ref{cor:cemi} also covers families whose sum is trace nonincreasing. The $C_m$ and $D_m$ inequalities condition on the full refined outcome. The squashed-entanglement conclusions also allow combined or discarded outcomes. Classical registers satisfy the joint block-diagonal condition \eqref{multi:hybrid-state}; the row concerning $\Esq$ for hybrid input marginals uses only the acted-on marginal, as in \eqref{multi:hybrid-squashed}.}
\label{multi:scope-table}
\end{minipage}
\end{center}

\Needspace{8\baselineskip}
\subsection{From classical registers to quantum inputs}\label{multi:dephasing}
\begin{proof}[Proof of Theorem~\ref{thm:multi-effects}]
Polar decomposition permits us to replace $K_{ki}$ by
$L_{ki}=\sqrt{P_{ki}}$: the remaining local partial isometries are
isometries on the occupied supports and preserve the entropies.
Write $\widehat\rho^k$ for the normalized output of these positive
filters, on the input spaces $A_1\cdots A_m$. Its probability is
still $p_k$, and its conditional information agrees with that of
the physical output $\rho^k$.
For $i\in S$, choose a common eigenbasis $\{|a\rangle\}_a$ of its
effects, and let $\Delta_i$ dephase $A_i$ in that basis.  Define
the coherent-copy isometry $V_i|a\rangle=|a\rangle_{A_i}|a\rangle_{Z_i}$.
For any positive operator $x$,
\begin{equation}\label{multi:dephasing-loss}
 C_{m,\mathrm h}(x)-C_{m,\mathrm h}(\Delta_i x)
  =\Ih(Z_i;A_{-i}|A_iE)_{V_ixV_i^{\dagger}}.
\end{equation}
Indeed, only the $A_iE$ and $A_{[m]}E$ entropy terms change.
Their difference is the loss of $I(A_i;A_{-i}|E)$ under dephasing;
the copy isometry and the chain rule give
\eqref{multi:dephasing-loss}.

Diagonal filters can be moved to the unconditioned copy:
\begin{equation}\label{multi:copy-filter}
 V_iL_{ki}=(I_{A_i}\otimes L_{ki}^{Z_i})V_i.
\end{equation}
Replacing $A_i$ by its isomorphic copy $Z_i$ in
\eqref{multi:complete} gives a complete bipartite product instrument
across $Z_i:A_{-i}$.  It leaves the conditioning system $A_iE$
untouched.  Theorem~\ref{thm:cmi} therefore shows that the right
side of \eqref{multi:dephasing-loss} cannot increase on average.
The register $A_i$ need not be classical in the copied state.

Dephase all parties in $S$, in any order, and write
$\Delta_S=\prod_{i\in S}\Delta_i$.  These dephasings commute with
the positive product filters and leave the outcome probabilities
unchanged.  Apply the loss inequality after each preceding dephasing
and telescope to obtain
\begin{equation}\label{multi:telescope-dephasing}
 C_m(\rho)-C_m(\Delta_S\rho)
 \geq\sum_{k:p_k>0}p_k
       \bigl[C_m(\widehat\rho^k)-C_m(\Delta_S\widehat\rho^k)\bigr].
\end{equation}
The state $\Delta_S\rho$ has at most two quantum acted-on parties.
Theorem~\ref{thm:multi-hybrid} gives
$C_m(\Delta_S\rho)\geq\sum_kp_kC_m(\Delta_S\widehat\rho^k)$.
Adding this inequality to \eqref{multi:telescope-dephasing}
proves the $C_m$ assertion for the positive-filter outputs.
Restoring the local partial isometries gives the physical outputs.

For $D_m$, purify the original input as $\psi_{A_{[m]}EF}$.
The effect condition is unchanged, and the output for every refined product-Kraus
outcome of this purification remains pure.  Apply the proved $C_m$
inequality with conditioning system $F$, then use
\eqref{multi:duality} at input and in every nonzero outcome.
This proves the $D_m$ assertion.
\end{proof}

\subsection{Squashed entanglement and adaptive protocols}\label{multi:squashed}
The multipartite squashed entanglement~\cite{YangEtAl2009,AvisHaydenSavov2008} is defined as
\begin{equation}\label{multi:squashed-definition}
 \Esq(A_1;\ldots;A_m)_\rho
   \coloneqq\frac12\inf_{\tau:\,\Tr_E\tau=\rho}C_m(A_1;\ldots;A_m|E)_\tau
   =\frac12\inf_{\tau:\,\Tr_E\tau=\rho}D_m(A_1;\ldots;A_m|E)_\tau.
\end{equation}
The equality of the two infima is due to Davis, Shirokov, and Wilde~\cite[Theorem~7]{DavisShirokovWilde2018} and follows from the purification duality~\eqref{multi:duality}. We use the factor $1/2$ in~\eqref{multi:squashed-definition}, as in~\cite{AvisHaydenSavov2008,DavisShirokovWilde2018}.
The auxiliary dimension is unrestricted and no infimum is assumed to be attained.

CEMI bounds this measure from above~\cite[Eq.~(5.25)]{Wilde2015}. To see why, let $E=E_1\cdots E_m$ and $E_{-i}=E_1\cdots E_{i-1}E_{i+1}\cdots E_m$. Expanding the conditional entropies gives, for every extension $\omega_{AE}$,
\begin{equation}\label{cemi:comparison-increment}
J_m(\omega)=C_m(A_1;\ldots;A_m|E)_\omega
 +\sum_{i=1}^m I(A_i;E_{-i}|E_i)_\omega.
\end{equation}
The sum is nonnegative, and $\omega_{AE}$ is an admissible extension for the squashed-entanglement infimum. Taking the CEMI infimum therefore proves
\begin{equation}\label{cemi:squashed-comparison}
\EI(A_1;\ldots;A_m)_\rho\geq\Esq(A_1;\ldots;A_m)_\rho.
\end{equation}
The correction terms in~\eqref{cemi:comparison-increment} can change under a separable instrument. Monotonicity of their sum with $C_m$ does not imply monotonicity of $C_m$ alone. The CEMI theorem therefore leaves the unrestricted ordinary squashed-entanglement question open.

\begin{corollary}[Multipartite squashed entanglement]
\label{multi:squashed-corollary}
Let $(\mathcal T_j)_j$ be an instrument obtained by a finite adaptive
composition of steps admitting refinements as in
Theorem~\ref{thm:multi-effects}, followed by any coarsening of the
reported outcomes.  If $p_j=\Tr\mathcal T_j(\rho)$ and
$\omega^j=\mathcal T_j(\rho)/p_j$ for $p_j>0$, then
\begin{equation}\label{multi:squashed-monotonicity}
 \Esq(A_1;\ldots;A_m)_\rho
  \geq\sum_{j:p_j>0}p_j\Esq(A'_1;\ldots;A'_m)_{\omega^j}.
\end{equation}
The two exceptional parties and the common eigenbases may change
between steps and may depend on the preceding outcomes.
\end{corollary}
\begin{proof}
For an arbitrary input extension, apply
Theorem~\ref{thm:multi-effects} conditionally on the full preceding
refined transcript at every step, and average.  This proves the
$C_m$ and $D_m$ inequalities for the complete transcript.
If an operation is chosen using only a coarser reported history,
the same complete next-step instrument is used on each compatible
refined history. No access to hidden labels is required.
For each reported outcome $j$, retain its unreported refinement
labels in the output extension.  Their classical average identity
and the definition of the output squashed entanglement give
\eqref{multi:squashed-monotonicity} after taking the input infimum,
exactly as in Corollary~\ref{cor:squashed}.
\end{proof}

This class includes finite-round LOCC and all finite adaptive
protocols of bipartite separable steps on selected pairs.  Its
composite Kraus effects need not commute: the conclusion follows
step by step.  The conditional-information inequalities require the
full refined transcript; \eqref{multi:squashed-monotonicity} also
allows it to be discarded.

For the acted-on marginal of \eqref{multi:hybrid-state}, let
$p_{\mathbf x}=\Tr\tau^{\mathbf x}$ and
$\rho_{AB}^{\mathbf x}=\Tr_E\tau^{\mathbf x}/p_{\mathbf x}$ for
$p_{\mathbf x}>0$.  Its local classical flags give
\begin{equation}\label{multi:hybrid-squashed}
 \Esq(A;X_2;\ldots;X_{m-1};B)_\rho
   =\sum_{\mathbf x:p_{\mathbf x}>0}p_{\mathbf x}
                      \Esq(A;B)_{\rho^{\mathbf x}}.
\end{equation}
For a fixed $\mathbf x$, the middle registers are in pure basis states. Every extension factors on those registers, so $C_m$ reduces to bipartite conditional mutual information and the corresponding state's squashed entanglement is exactly $\Esq(A;B)_{\rho^{\mathbf x}}$.
The upper bound follows by combining extensions approaching the
conditional infima and recording the full classical tuple in the
conditioning register. There are finitely many tuples, so the total
approximation error can tend to zero. The lower bound follows by
measuring and broadcasting the flags and
using ordinary strong LOCC monotonicity \cite{YangEtAl2009}.
For each fixed $\mathbf x$, the weighted endpoint family in
\eqref{apphyb:block-completeness} is a complete bipartite instrument.
Write $r(k|\mathbf x)$ for its outcome probabilities and
$\sigma_{AB}^{k,\mathbf x}$ for its normalized outputs. The other
output registers are prepared locally from $k$ and $\mathbf x$.
Thus, for reported outputs $\omega^j$ with probabilities $q_j$,
convexity and Corollary~\ref{cor:squashed} give
\begin{align}
\sum_jq_j\Esq(\omega^j)
&\leq\sum_{\mathbf x}p_{\mathbf x}
       \sum_kr(k|\mathbf x)\Esq(A';B')_{\sigma^{k,\mathbf x}}\\
&\leq\sum_{\mathbf x}p_{\mathbf x}\Esq(A;B)_{\rho^{\mathbf x}}.
\label{multi:hybrid-reduction}
\end{align}
Zero-probability terms are omitted. This proves monotonicity for
the hybrid marginal under arbitrary separable instruments, even
when refinement labels or the input flags are forgotten.
The fixed-extension inequality of Theorem~\ref{thm:multi-hybrid}
also controls quantum conditioning information.

\subsection{Two unrestricted consequences and the open case}\label{multi:unrestricted}
\begin{corollary}[The symmetric sum]\label{multi:sum-corollary}
For every complete refined fully separable instrument and arbitrary
quantum $E$,
\begin{equation}\label{multi:sum}
 (C_m+D_m)(\rho)\geq\sum_{k:p_k>0}p_k(C_m+D_m)(\rho^k).
\end{equation}
\end{corollary}
\begin{proof}
Expanding entropies gives
$C_m+D_m=\sum_{i=1}^m I(A_i;A_{-i}|E)$.
The instrument is bipartite separable across every cut
$A_i:A_{-i}$.  Apply Theorem~\ref{thm:cmi} to each term and sum.
\end{proof}

\begin{lemma}[Classical conditioning]\label{multi:classical-E}
If $E$ is classical, $C_m$ satisfies
\eqref{multi:monotonicity} under every complete refined fully
separable instrument, with no restriction on the acted-on systems.
\end{lemma}
\begin{proof}
This is also a consequence of Theorem~\ref{thm:cemi-extension} with trivial local auxiliaries, followed by averaging over classical $E$. For a direct proof, use the relative entropy in~\eqref{cemi:relative}; the same notation for probability distributions denotes classical relative entropy.
First omit $E$ and set $\sigma=\bigotimes_i\rho_{A_i}$, so that
$C_m(\rho)=D(\rho\Vert\sigma)$.  The flagged instrument sends
$\rho,\sigma$ to ensembles $(p_k,\rho^k)$ and $(q_k,\sigma^k)$,
respectively, with every $\sigma^k$ a product state.  Data processing
and the direct-sum rule for relative entropy give
\begin{equation}
 C_m(\rho)\geq D(p\Vert q)+\sum_{k:p_k>0}p_kD(\rho^k\Vert\sigma^k)
             \geq\sum_{k:p_k>0}p_kC_m(\rho^k).
\end{equation}
The last step uses
$D(\eta\Vert\bigotimes_i\zeta_i)
=C_m(\eta)+\sum_iD(\eta_{A_i}\Vert\zeta_i)$.
The required support inclusion follows from
$\operatorname{supp}\rho\subseteq\operatorname{supp}\sigma$.
For classical $E$, apply this argument to every conditional input
and average, retaining both $E$ and the outcome.
\end{proof}

With arbitrary quantum inputs and unrestricted noncommuting effect
families at three or more parties, monotonicity of either individual
quantity remains open here.  Equation~\eqref{multi:duality} makes
the two general conjectures equivalent.  The sum inequality does
not separate its summands, and equality of the two infima in
\eqref{multi:squashed-definition} does not identify the infimum of
their sum with the sum of their infima.

\subsection{Conference key and catalysts}\label{multi:applications}
A conference key is a uniform classical variable shared by all
$m$ parties and independent of Eve. In the corresponding private
state, party $i$ holds a key register $K_i$ of dimension $K$ and
an arbitrary shield $S_i$. The state has the form
\cite{AugusiakHorodecki2009}
\begin{equation}\label{multi:private-state}
\gamma^{K,m}_{K_{[m]}S_{[m]}}
=\frac1K\sum_{a,b=0}^{K-1}
\ket{a^m}\!\bra{b^m}_{K_{[m]}}\otimes
 U_a\theta_{S_{[m]}}U_b^{\dagger},
\end{equation}
where $\ket{a^m}=\ket a_{K_1}\otimes\cdots\otimes\ket a_{K_m}$,
$\theta$ is a state of the joint shield, and each $U_a$ is a
unitary on that shield. Common coordination labels are public,
as in Section~\ref{sec:private-setting}; local processing environments
may be retained as shields
\cite[Section~2.4]{SeshadreesanTakeokaWilde2016}.

In the restricted public model, at every history the instrument
retaining the actual public outcome must admit a refinement
satisfying Theorem~\ref{thm:multi-effects} on the full local
laboratories. Each refinement label is assigned to its actual
public outcome. We must check that retaining the local processing
environments preserves this condition. At one public
step, the map for each actual public outcome $y$ is the product completely
positive map $\bigotimes_i\mathcal E_{yi}$, as in
\eqref{eq:public-sep}. Set $R_{yi}=\mathcal E_{yi}^{\dagger}(I)$. A local Kraus-column dilation,
as in \eqref{eq:public-sep-lift}, has Gram operator $R_{yi}$.
Fix such an admissible refined product family. For each public
outcome $y$, its operators $M_k$ with $k\mapsto y$ give a Kraus
representation of $\bigotimes_i\mathcal E_{yi}$. Applying the
adjoint maps to the identity gives
\begin{equation}\label{multi:public-refinement}
\bigotimes_iR_{yi}=\sum_{k:\,k\mapsto y}\bigotimes_iP_{ki}.
\end{equation}
For a nonzero public outcome, partial trace over all inputs except
$A_i$ gives
\begin{equation}\label{multi:public-effect}
R_{yi}=\sum_{k:\,k\mapsto y}
 \frac{\prod_{\ell\ne i}\Tr P_{k\ell}}
      {\prod_{\ell\ne i}\Tr R_{y\ell}}\,P_{ki}.
\end{equation}
Thus the enlarged effects are positive combinations of the original
commuting effects at every restricted party, and commute there as
well. Zero public outcomes can be omitted. Appending local copies
of the public transcript and retaining prior shields does not
change this conclusion. The private-state formulation consequently
uses the same admissible class, at each history of the protocol.

Grouping a conference private state across any nontrivial cut
$S:S^c$ gives a bipartite private state of the same key dimension.
Within each group, a basis permutation maps
$|a\rangle^{\otimes r}$ to $|a\rangle|0\rangle^{\otimes(r-1)}$;
the extra registers join the shield.  Thus fidelity is preserved.
Define
\begin{equation}\label{multi:resource-bounds}
 B_{\mathrm{cut}}(\rho)
   =\min_{\varnothing\neq S\subsetneq[m]}\Esq(A_S;A_{S^c})_\rho,
 \qquad
 B_{\mathrm{multi}}(\rho)=\frac2m\Esq(A_1;\ldots;A_m)_\rho.
\end{equation}
For arbitrary public fully separable protocols producing an
$\varepsilon$-approximate conference private state from $n$ input
copies, Corollary~\ref{cor:state-key} across every cut gives
\begin{equation}\label{multi:cut-key}
 nB_{\mathrm{cut}}(\rho)+s_K(\varepsilon)\geq\log_2K,
 \qquad 0\leq\varepsilon<\tfrac12.
\end{equation}
This is the bipartite calibration \eqref{eq:private-calibration}
applied after grouping the parties across each cut.

The CEMI theorem supplies a second unrestricted bound. Define
\begin{equation}\label{cemi:key-resource}
B_{\mathrm{CEMI}}(\rho)\coloneqq\frac2m\EI(A_1;\ldots;A_m)_\rho.
\end{equation}

\begin{corollary}[Conference key under unrestricted public separable assistance]\label{cor:cemi-conference}
Let an $m$-party public fully separable protocol transform $\rho^{\otimes n}$ into an approximate conference private state of key dimension $K\geq2$, with fidelity at least $1-\varepsilon$ and $0\leq\varepsilon<1/2$. The assistance acts across the full local laboratories and may be adaptive. Then
\begin{equation}\label{cemi:conference-finite}
(1-2\varepsilon)\log_2K
\leq n\min\{B_{\mathrm{cut}}(\rho),B_{\mathrm{CEMI}}(\rho)\}+h_2(\varepsilon).
\end{equation}
Consequently, every achievable vanishing-error conference-key rate in this model satisfies
\begin{equation}\label{cemi:conference-rate}
R_{\mathrm{conf}}\leq\min\{B_{\mathrm{cut}}(\rho),B_{\mathrm{CEMI}}(\rho)\}.
\end{equation}
These bounds also hold for catalytic private-state conversion when the target key and shield registers are separate from an initially independent finite catalyst whose entire marginal is returned exactly. The target and returned catalyst may be correlated.
\end{corollary}
\begin{proof}
Retaining local processing environments and copies of the public transcript gives a fully separable protocol on the enlarged laboratories, by the $m$-party version of~\eqref{eq:public-sep-lift}--\eqref{eq:public-global-isometry}. No commutation restriction is needed for Corollary~\ref{cor:cemi}. For its final enlarged state $\eta$, additivity and monotonicity give $n\EI(\rho)\geq\EI(\eta)$. Let $\omega$ be the stated approximate private-state target, obtained from $\eta$ by discarding any other local registers. The comparison~\eqref{cemi:squashed-comparison}, local monotonicity of squashed entanglement, and the approximate-private-state estimate of George et al.~\cite[Theorem~5.7]{GeorgeEtAlInPreparation} give
\begin{equation}\label{cemi:conference-calibration}
n\EI(\rho)\geq\EI(\eta)\geq\Esq(\eta)\geq\Esq(\omega)
\geq\frac m2\bigl[\log_2K-s_K(\varepsilon)\bigr].
\end{equation}
Combine this with the cut bound~\eqref{multi:cut-key}, and use $s_K(\varepsilon)\leq h_2(\varepsilon)+2\varepsilon\log_2K$ to obtain~\eqref{cemi:conference-finite}. Divide by $n$ and let the error tend to zero to obtain~\eqref{cemi:conference-rate}. For the catalytic statement, the approximate private-state target is a marginal on registers disjoint from the returned catalyst, so Corollary~\ref{cor:cemi-catalytic} bounds that target's CEMI by $n\EI(\rho)$. The same cancellation for bipartite squashed entanglement across each cut follows from Corollary~\ref{cor:catalytic}. Both bounds therefore survive exact catalyst return. This argument requires the stated private-state target; a coherent representation of a catalytic classical-key protocol that uses the catalyst itself as part of the shield does not supply that hypothesis.
\end{proof}

For the adaptive class of Corollary~\ref{multi:squashed-corollary},
multipartite additivity \cite[Section~IV.C, Proposition~4]{YangEtAl2009}
bounds the output squashed entanglement by $n\Esq(A_1;\ldots;A_m)_\rho$.
The multipartite private-state estimate of George et al.
\cite[Theorem~5.7]{GeorgeEtAlInPreparation} therefore gives
\begin{equation}\label{multi:conference-calibration}
\frac m2\log_2K\leq n\Esq(A_1;\ldots;A_m)_\rho
 +\frac m2s_K(\varepsilon),\qquad 0\leq\varepsilon<\tfrac12.
\end{equation}
The key-size term and the error correction both have the
factor $m/2$, in the normalization \eqref{multi:squashed-definition}.
Dividing by this factor and combining with \eqref{multi:cut-key} yields
\begin{equation}\label{multi:conference-finite}
\log_2K\leq n\min\{B_{\mathrm{cut}}(\rho),B_{\mathrm{multi}}(\rho)\}
 +s_K(\varepsilon).
\end{equation}
Since $\log_2(K^2-1)\leq2\log_2K$, rearrangement gives
\begin{equation}\label{multi:conference-rearranged}
\frac{\log_2K}{n}
\leq
\frac{\min\{B_{\mathrm{cut}}(\rho),B_{\mathrm{multi}}(\rho)\}
      +h_2(\varepsilon)/n}
     {1-2\varepsilon},\qquad 0\leq\varepsilon<\tfrac12.
\end{equation}
For a sequence with $\varepsilon_n\to0$, the denominator is
eventually positive and tends to one, while the remaining correction
vanishes. No prior growth bound on $K_n$ is needed. We obtain
\begin{equation}\label{multi:conference-rate}
 R_{\mathrm{conf}}\leq
 \min\{B_{\mathrm{cut}}(\rho),B_{\mathrm{multi}}(\rho)\}.
\end{equation}
Here $R_{\mathrm{conf}}$ denotes an achievable asymptotic rate for
the specified class.  Under unrestricted public fully separable assistance, Corollary~\ref{cor:cemi-conference} gives the bound with $B_{\mathrm{CEMI}}$ in place of $B_{\mathrm{multi}}$. Since~\eqref{cemi:squashed-comparison} gives $B_{\mathrm{CEMI}}\geq B_{\mathrm{multi}}$, the latter is the sharper bound when the restricted-class hypothesis holds.
This normalization agrees with
$\Esq(\mathrm{GHZ}_K)=\frac m2\log_2K$
\cite[Section~VII.G]{DavisShirokovWilde2018}.
The same statements bound GHZ distillation, which has trivial shields.

Finally, the cancellation argument of Corollary~\ref{cor:catalytic}
applies to multipartite squashed entanglement for the proved
adaptive class, using its additivity and strong superadditivity
\cite{YangEtAl2009}.  The step condition is imposed on each full
local laboratory, including its catalyst share.  An initially
independent catalyst may become correlated with the target, provided
its entire marginal is returned exactly.  For unrestricted fully separable conversions, the same argument applies across each fixed bipartition, and Corollary~\ref{cor:cemi-catalytic} supplies the CEMI constraint for all parties together.  These statements do not require a bound on the finite
catalyst dimension.

\section{Conclusion}\label{sec:conclusion}

\subsection{Summary}
Product completeness suffices to prove strong monotonicity of two entanglement measures defined by optimizing over extensions: bipartite squashed entanglement and multipartite CEMI. In the bipartite proof, a comparison of local information losses yields a bilinear bound whose sum is fixed by completeness. For CEMI, a product reference gives an exact decomposition into nonnegative data-processing gaps. The CEMI theorem covers incomplete product-Kraus families without a separable completion.

These theorems extend constraints on key distillation and exact catalytic state conversion to separable assistance, allowing correlations with an exactly returned catalyst. The finite-error key estimates use the private-state bounds of George et al.~\cite{GeorgeEtAlInPreparation}. For ordinary multipartite squashed entanglement, the proved instrument class has commuting local effect families at all but at most two parties and also includes finite adaptive compositions of such steps. A complementary conditional-information theorem permits unrestricted instruments when all but at most two parties have classical inputs. The unrestricted sum theorem leaves the individual conditional-information inequalities open.

\subsection{Future directions}
The central multipartite question is whether the individual conditional information quantities remain monotone under every complete product-Kraus instrument, with arbitrary quantum input and conditioning. Purification duality makes their unrestricted every-extension statements equivalent. The sum theorem does not separate the two quantities, and the hybrid proof uses classical weights that commute with the fixed recovery references. A proof for three fully noncommuting local effect families therefore requires an additional argument.

The CEMI proof shows how a product reference and the unchanged average auxiliary marginal yield a monotonicity inequality through data processing. Identifying other correlation measures that admit such a decomposition is a natural direction. For conditional mutual information itself, the completeness equality is a substantive hypothesis of Theorem~\ref{thm:cmi}. The unnormalized weighted contributions of selected outcomes of a separable instrument are covered by dropping nonnegative terms, but the argument does not establish the same inequality for every product-Kraus family satisfying only $I\geq\sum_kA_k^\dagger A_k\otimes B_k^\dagger B_k$ without a separable completion. Determining the scope of that stronger statement is a separate question. It would also be useful to identify other information quantities for which the loss under one local instrument is monotone under instruments on the other system, since the binary-instrument argument isolates this property as the source of the result.

\section*{Acknowledgments}
\addcontentsline{toc}{section}{Acknowledgments}
The author acknowledges support from the School of Electrical and Computer Engineering at Cornell University.

\Needspace{9\baselineskip}
\section*{Statement on the use of artificial intelligence}
\addcontentsline{toc}{section}{Statement on the use of artificial intelligence}
OpenAI's ChatGPT was used to assist with proof formulation and development, mathematical exploration, literature searches, manuscript drafting and revision, and LaTeX preparation. Separately prompted AI instances were also used for internal checks of mathematical arguments and exposition. These checks do not constitute independent human peer review or formal verification. Responsibility for the manuscript rests with the author.

\FloatBarrier
\bibliographystyle{unsrtnat}
{\small
\renewcommand{\bibsection}{\section*{\refname}\addcontentsline{toc}{section}{References}}
\setlength{\bibsep}{3pt plus 1pt minus 1pt}
\interlinepenalty=10000
\bibliography{references}}
% BEGIN embedded infinite_dimensions.tex
\appendix
\section{Proof of the hybrid input theorem}\label{app:hybrid-proof}

We prove Theorem~\ref{thm:multi-hybrid}. The argument for $C_m$ has two parts. A version of the bipartite rectangle bound controls an entropy expression with fixed reference operators. A recovery construction controls the difference between that expression and $C_m$. Its error grows only logarithmically with the number of copies, so additivity removes the error. The shorter proof for $D_m$ is given separately at the end.

Except in the final subsection, logarithms in this appendix are natural. Write
\begin{equation}
\mathcal C_m=(\ln 2)C_m,\qquad
\mathcal C_{m,\mathrm h}=(\ln 2)C_{m,\mathrm h},\qquad
D(X\Vert Y)=\Tr X(\ln X-\ln Y).
\end{equation}
Thus $D$ has no linear trace correction. For $p=\Tr X>0$ and $q=\Tr Y>0$,
\begin{equation}
D(X\Vert Y)=pD(X/p\Vert Y/q)+p\ln(p/q).
\end{equation}
A trace-preserving channel preserves $p$ and $q$, so normalized relative-entropy data processing proves the same property for $D$, even when the traces differ. Nonnegativity of normalized relative entropy also gives
\begin{equation}\label{apphyb:scalar}
D(X\Vert Y)\geq p\ln(p/q)\geq p-q.
\end{equation}
Logarithms are taken on the appropriate supports. We first use positive definite input blocks and strictly positive filters; the limiting arguments are supplied below.

\subsection{Classical filters and arbitrary quantum outputs}\label{apphyb:preparation}

Write the input as
\begin{equation}\label{apphyb:input}
\rho=\sum_{\mathbf x}\ket{\mathbf x}\!\bra{\mathbf x}_{X_2\cdots X_{m-1}}
\otimes\tau_{\mathbf x}^{ABE},
\qquad \tau_{\mathbf x}\geq0,\quad \sum_{\mathbf x}\Tr\tau_{\mathbf x}=1.
\end{equation}
Consider an arbitrary local Kraus operator $L_{kj}:X_j\to X_j'$ at a classical input party. Set
\begin{equation}
a_{kj}(x)=\|L_{kj}\ket{x}\|^2,\qquad
A_{kj}=\sum_x\sqrt{a_{kj}(x)}\ket{x}\!\bra{x}.
\end{equation}
We also write $a_{kj}=A_{kj}^2$ for the diagonal operator with entries $a_{kj}(x)$.
If $a_{kj}(x)>0$, let $\ket{v_{kj,x}}=L_{kj}\ket{x}/\sqrt{a_{kj}(x)}$; otherwise choose any unit vector in $X_j'$. The channel
\begin{equation}\label{apphyb:prepare-channel}
\mathcal Q_{kj}(z)=\sum_x\bra{x}z\ket{x}\,
 \ket{v_{kj,x}}\!\bra{v_{kj,x}}
\end{equation}
is trace preserving. On any input that is classical on $X_j$, applying $A_{kj}$ and then $\mathcal Q_{kj}$ gives exactly the same output as applying $L_{kj}$. This remains true with arbitrary correlations with the other systems.

Replacing every $L_{kj}$ by $A_{kj}$ also preserves completeness. Indeed, each classical diagonal block of the original completeness identity is
\begin{equation}\label{apphyb:block-completeness}
\sum_k w_k(\mathbf x)\,
 K_{kA}^{\dagger}K_{kA}\otimes K_{kB}^{\dagger}K_{kB}=I_{AB},
\qquad
w_k(\mathbf x)=\prod_{j=2}^{m-1}a_{kj}(x_j).
\end{equation}
These are exactly the diagonal blocks of the replacement instrument, whose off-diagonal blocks vanish. It is therefore a complete instrument on the full input space. We may prove the two inequalities for these diagonal filters and apply the channels \eqref{apphyb:prepare-channel} afterward, separately in each outcome. Local data processing for both quantities follows from \eqref{multi:chains} and Lemma~\ref{lem:local}. Finally, polar decomposition lets us use positive endpoint filters: their output partial isometries preserve both quantities on the occupied supports.

\subsection{The rectangle bound with fixed references}\label{apphyb:rectangle-section}

We need the bipartite proof with reference operators that are not necessarily the input marginals. Let $\tau_{ABE}>0$, and fix $T_A>0$ on $AE$, $T_B>0$ on $BE$, and $\sigma>0$ on $E$. For positive effects $P,Q$, put
\begin{equation}
x=(\sqrt P\otimes\sqrt Q)\tau(\sqrt P\otimes\sqrt Q),\qquad
\eta_A=\sqrt P\,T_A\sqrt P,\quad
\eta_B=\sqrt Q\,T_B\sqrt Q,
\end{equation}
with identities on $E$ implicit, and define
\begin{equation}\label{apphyb:Phi}
\Phi(P,Q)=\Tr x\ln x-\Tr x_{AE}\ln\eta_A
-\Tr x_{BE}\ln\eta_B+\Tr x_E\ln\sigma.
\end{equation}
The references need not be normalized or mutually compatible. The function $\Phi$ can be negative, but it is separately homogeneous:
$\Phi(aP,bQ)=ab\Phi(P,Q)$ for $a,b>0$.

\begin{lemma}[Fixed-reference rectangle bound]\label{apphyb:rectangle}
The bilinear form
\begin{equation}
b(P,Q)=
\left.\frac{\partial^2}{\partial s\,\partial t}
\Phi(I-sP,I-tQ)\right|_{s=t=0}
\end{equation}
satisfies $b(P,Q)\geq\Phi(P,Q)$ and $b(I,I)=\Phi(I,I)$. Consequently,
\begin{equation}\label{apphyb:Phi-sum}
\sum_kP_k\otimes Q_k=I
\quad\Longrightarrow\quad
\sum_k\Phi(P_k,Q_k)\leq\Phi(I,I).
\end{equation}
\end{lemma}
\begin{proof}
We check the local-loss fact needed to reuse Lemmas~\ref{lem:rectangle} and~\ref{lem:bilinear}. For Bob's binary effects $Q_0=tQ$ and $Q_1=I-tQ$, define
\begin{equation}
L_B(P)=\Phi(P,I)-\Phi(P,Q_0)-\Phi(P,Q_1).
\end{equation}
Let $\mathcal N_B$ retain the outcome, so that
$\mathcal N_B(T_B)=\bigoplus_{r=0}^1\sqrt{Q_r}\,T_B\sqrt{Q_r}$.
Expanding the definition of $\Phi$ identifies this loss as
\begin{equation}\label{apphyb:loss}
L_B(P)=D(x(P,I)\Vert P\otimes T_B)
-D(\mathcal N_B(x(P,I))\Vert P\otimes\mathcal N_B(T_B)).
\end{equation}
The terms involving $\ln P$, $\ln\eta_A$, and $\ln\sigma$ cancel because the channel leaves the relevant marginals unchanged. Thus $L_B(P)\geq0$ by data processing.

To compare this loss before and after Alice's instrument, dilate $\mathcal N_B$ to an isometry $V_B:B\to B'KF$, with outcome register $K$ and discarded system $F$. Set $R=B'KE$, write $z_{ARF}$ for the dilated actual operator, and let $\theta_{RF}=(V_B\otimes I_E)T_B(V_B^\dagger\otimes I_E)$, with tensor factors regrouped. Expansion of \eqref{apphyb:loss} gives
\begin{equation}\label{apphyb:loss-entropy}
L_B(P)=-H_{\mathrm e}(F|AR)_z
+\Tr z_R\ln\theta_R-\Tr z_{RF}\ln\theta_{RF},
\end{equation}
where $H_{\mathrm e}(X)=-\Tr X\ln X$ and conditional entropy is the difference of the corresponding entropies. The dilated reference can be singular, but $\operatorname{supp}z_{RF}\subseteq\operatorname{supp}\theta_{RF}$ and $\operatorname{supp}z_R\subseteq\operatorname{supp}\theta_R$; the reference logarithms are restricted to these supports. If Alice's instrument has unnormalized outputs $z^j_{A'RF}$ and retained outcome $J$, let $\widetilde z=\sum_jz^j\otimes\ket j\bra j_J$. To see the required conditional-entropy inequality, dilate Alice's complete flagged channel to an isometry $W:A\to A'JG$ and write $\widehat z=(W\otimes I_{RF})z(W^\dagger\otimes I_{RF})$. Isometric invariance and the chain rule give
\begin{align}
H_{\mathrm e}(F|AR)_z
&=H_{\mathrm e}(F|A'JGR)_{\widehat z}\\
&=H_{\mathrm e}(F|A'JR)_{\widehat z}
  -I_{\mathrm e,\mathrm h}(F;G|A'JR)_{\widehat z}.
\end{align}
Here $I_{\mathrm e,\mathrm h}=(\ln2)\Ih$ is nonnegative, and tracing out $G$ gives $\widetilde z$. Classical averaging therefore yields
\begin{equation}\label{apphyb:loss-processing}
H_{\mathrm e}(F|AR)_z
\leq H_{\mathrm e}(F|A'RJ)_{\widetilde z}
=\sum_jH_{\mathrm e}(F|A'R)_{z^j}.
\end{equation}
The last two terms in \eqref{apphyb:loss-entropy} sum back to their input values because they are linear in $z_{RF}$ and their reference is fixed. The minus sign before the conditional entropy therefore gives the same loss comparison as in Lemma~\ref{lem:loss}. For Alice's binary filters $\sqrt{sP}$ and $\sqrt{I-sP}$, it reads $L_B(I)\geq sL_B(P)+L_B(I-sP)$. Interchanging the parties also gives local monotonicity of $\Phi$.

The two binary instruments used in Lemma~\ref{lem:rectangle} now give
\begin{equation}
\Phi(I,I)-\Phi(I-sP,I)-\Phi(I,I-tQ)
+\Phi(I-sP,I-tQ)\geq st\,\Phi(P,Q).
\end{equation}
The argument uses the loss comparison above and nonnegativity of the local losses; it does not require $\Phi$ to be nonnegative. Divide by $st$ and take $s,t\downarrow0$. Smoothness near the identity, bilinearity of the mixed derivative, and homogeneity give the claimed bilinear upper bound, exactly as in Lemma~\ref{lem:bilinear}. Summing this bound over completeness proves \eqref{apphyb:Phi-sum}.
\end{proof}

\subsection{Separating the reference correction}\label{apphyb:separation}

The rectangle bound will control a quantity $F$ that differs from the desired conditional information by a correction $J$. This correction need not be nonnegative; we will bound its sum using completeness.

Fix the input \eqref{apphyb:input}, and use its marginals
\begin{equation}
T_A=\rho_{AE},\quad T_B=\rho_{BE},\quad
T_j=\rho_{X_jE}=\sum_x\ket{x}\!\bra{x}\otimes t_{j,x},
\quad \sigma=\rho_E.
\end{equation}
For one outcome with endpoint filters $K_A,K_B$ and classical weights $a_j$, let
\begin{equation}
\gamma=\sum_{\mathbf x}\ket{\mathbf x}\!\bra{\mathbf x}
\otimes w(\mathbf x)(K_A\otimes K_B)\tau_{\mathbf x}
(K_A^\dagger\otimes K_B^\dagger).
\end{equation}
Denote its marginals on $AE,BE,X_jE,E$ by $\Gamma_A,\Gamma_B,\Gamma_j,\Omega$, respectively, and put $p=\Tr\gamma$. Set $\eta_A=K_AT_AK_A^\dagger$ and $\eta_B=K_BT_BK_B^\dagger$. The correction below pairs each actual marginal with a filtered reference fixed by the input:
\begin{center}
\begin{tabular}{@{}lcccc@{}}
\toprule
System & $AE$ & $BE$ & $X_jE$ & $E$\\
Actual marginal & $\Gamma_A$ & $\Gamma_B$ & $\Gamma_j$ & $\Omega$\\
Reference & $\eta_A$ & $\eta_B$ & $a_jT_j$ & $\sigma$\\
\bottomrule
\end{tabular}
\end{center}
Define
\begin{align}
J&=D(\Gamma_A\Vert\eta_A)+D(\Gamma_B\Vert\eta_B)
+\sum_{j=2}^{m-1}D(\Gamma_j\Vert a_jT_j)
-(m-1)D(\Omega\Vert\sigma),\label{apphyb:J}\\
F&=\mathcal C_{m,\mathrm h}(\gamma)+J.\label{apphyb:F}
\end{align}
All output marginal entropy terms cancel in $F$, leaving
\begin{align}
F={}&\Tr\gamma\ln\gamma-\Tr\Gamma_A\ln\eta_A
     -\Tr\Gamma_B\ln\eta_B
   -\sum_{j=2}^{m-1}\Tr\Gamma_j\ln(a_jT_j)
     +(m-1)\Tr\Omega\ln\sigma.
\label{apphyb:F-cancelled}
\end{align}

Let $\Phi_{\mathbf x}$ be \eqref{apphyb:Phi} for $\tau_{\mathbf x}$ and the fixed references $T_A,T_B,\sigma$. Expanding \eqref{apphyb:F} block by block gives
\begin{equation}\label{apphyb:F-blocks}
F_k=\sum_{\mathbf x}w_k(\mathbf x)\Phi_{\mathbf x}(P_k,Q_k)
-\sum_{j=2}^{m-1}\Tr\Gamma_{kj}\ln T_j
+(m-2)\Tr\Omega_k\ln\sigma,
\end{equation}
where $P_k=K_{kA}^\dagger K_{kA}$ and $Q_k=K_{kB}^\dagger K_{kB}$. Here the term $\ln w_k(\mathbf x)$ cancels the sum of the classical $\ln a_{kj}(x_j)$ terms.

For each $\mathbf x$, \eqref{apphyb:block-completeness} permits application of Lemma~\ref{apphyb:rectangle}, absorbing $w_k(\mathbf x)$ into one endpoint effect. The same completeness identity leaves $(\tau_{\mathbf x})_E$ unchanged after averaging over $k$. Hence $\sum_k\Gamma_{kj}=T_j$ and $\sum_k\Omega_k=\sigma$. Summing \eqref{apphyb:F-blocks}, the reference terms average exactly, and we obtain
\begin{equation}\label{apphyb:F-sum}
\sum_k F_k\leq\mathcal C_m(\rho).
\end{equation}
Thus it suffices to control the negative part of the summed corrections. On $n$ independent copies we will prove
\begin{equation}\label{apphyb:correction-goal}
\sum_{k^n}J_{n,k^n}\geq-\varepsilon_n,
\qquad \varepsilon_n=O(\ln n).
\end{equation}
Both the input information and the average output information are additive for this repeated instrument. Dividing by $n$ will therefore remove the correction.

\subsection{One recovery step with an arbitrary source}\label{apphyb:recovery-section}

For a positive definite matrix $Y=\sum_\lambda\lambda\Pi_\lambda$, define its pinching map by
\begin{equation}\label{apphyb:pinching-definition}
\mathcal P_Y(Z)=\sum_\lambda\Pi_\lambda Z\Pi_\lambda,
\end{equation}
and let $\nu(Y)$ count its distinct eigenspaces. Pinching removes the blocks between different eigenspaces. Its operator inequality and the operator monotonicity of the logarithm imply
\begin{equation}\label{apphyb:pinching}
\mathcal P_Y(Z)\geq Z/\nu(Y),\qquad
\ln\mathcal P_Y(Z)\geq\ln Z-\ln\nu(Y)\,I\quad(Z>0).
\end{equation}
For the first inequality, write a vector as $v=\sum_\lambda v_\lambda$
with $v_\lambda=\Pi_\lambda v$. Cauchy--Schwarz gives
\begin{equation}\label{apphyb:pinching-proof}
\langle v,Zv\rangle
=\left\|\sum_\lambda Z^{1/2}v_\lambda\right\|^2
\leq\nu(Y)\sum_\lambda\|Z^{1/2}v_\lambda\|^2
=\nu(Y)\langle v,\mathcal P_Y(Z)v\rangle.
\end{equation}
Applying the operator-monotone logarithm proves the second inequality.
We use the pinched recovery construction of Sutter, Tomamichel, and Harrow~\cite[Sections 2.1 and 3.1]{SutterTomamichelHarrow2016}, proving explicitly the arbitrary-source variant needed here.

For a classical party $j$ and $n$ copies, abbreviate
$T=T_j^{\otimes n}$, $S_0=\sigma^{\otimes n}$, and $N=\Tr_{X_j^n}$. Define
\begin{equation}\label{apphyb:recovery}
\mathcal R_j^{(n)}(S)=
\mathcal P_T\!\left[
T^{1/2}N^\dagger\!\left(S_0^{-1/2}\mathcal P_{S_0}(S)S_0^{-1/2}\right)T^{1/2}
\right].
\end{equation}
This map is completely positive and trace preserving: before the final pinching its trace is
$\Tr S_0S_0^{-1/2}\mathcal P_{S_0}(S)S_0^{-1/2}=\Tr S$.
Moreover, $\mathcal R_j^{(n)}(S_0)=T$. Both $T$ and its spectral projectors are block diagonal in the classical register. Since $N^\dagger(Z)=I_{X_j^n}\otimes Z$, every operation in \eqref{apphyb:recovery} preserves this block structure, and the output is classical on $X_j^n$.

The next step updates a positive reference on $E^n$ using one classical party. Its cost is that party's term in $J$, together with a pinching error. Iterating these updates will leave only the two endpoint terms.

\Needspace{12\baselineskip}
\begin{lemma}[Weighted recovery step]\label{apphyb:step}
Let $\Gamma\geq0$ on $X_j^nE^n$ be classical on $X_j^n$, let $\Omega=N(\Gamma)$, and let $p=\Tr\Gamma$. For a strictly positive diagonal weight $a$ on $X_j^n$, put
\begin{equation}\label{apphyb:weighted-source}
\mathcal M_{j,a}(S)=N[a\,\mathcal R_j^{(n)}(S)],\qquad
\varepsilon_{j,n}=\ln\nu(T_j^{\otimes n})+\ln\nu(\sigma^{\otimes n}).
\end{equation}
Then, for every $S>0$ on $E^n$,
\begin{equation}\label{apphyb:step-inequality}
D(\Gamma\Vert aT)-D(\Omega\Vert S_0)
+D(\Omega\Vert S)+p\varepsilon_{j,n}
\geq D(\Omega\Vert\mathcal M_{j,a}(S)).
\end{equation}
In particular, $S$ need not be a tensor power.
\end{lemma}
\begin{proof}
Put $B=N^\dagger(S_0^{-1/2}\mathcal P_{S_0}(S)S_0^{-1/2})$.
The spectral projectors of $T$ commute with $T^{1/2}$, so
\begin{equation}\label{apphyb:recovery-factorization}
\mathcal R_j^{(n)}(S)
=T^{1/2}\mathcal P_T(B)T^{1/2}=T\mathcal P_T(B).
\end{equation}
Pinching gives $[\mathcal P_T(B),T]=0$ and
$[\mathcal P_{S_0}(S),S_0]=0$, so the logarithms of the corresponding products split into sums. In particular, $\ln B=N^\dagger(\ln\mathcal P_{S_0}(S)-\ln S_0)$ because $N^\dagger(Z)=I_{X_j^n}\otimes Z$. No commutation of $S$ and $S_0$ is assumed. Two applications of \eqref{apphyb:pinching} give
\begin{align}
\ln\mathcal R_j^{(n)}(S)
&=\ln T+\ln\mathcal P_T(B)\\
&\geq\ln T+
 N^\dagger(\ln\mathcal P_{S_0}(S)-\ln S_0)
-\ln\nu(T)\,I\\
&\geq\ln T+N^\dagger(\ln S-\ln S_0)-\varepsilon_{j,n}I.
\label{apphyb:log-recovery}
\end{align}
The middle line uses $N^\dagger(Z)=I_{X_j^n}\otimes Z$ and the commutation of $\mathcal P_{S_0}(S)$ with $S_0$. Since $a$ is scalar within each classical block, it commutes with both $T$ and $\mathcal R_j^{(n)}(S)$. Add $\ln a$ to \eqref{apphyb:log-recovery} and trace against $\Gamma$. The left side of \eqref{apphyb:step-inequality} is then at least
$D(\Gamma\Vert a\mathcal R_j^{(n)}(S))$.
Data processing under $N$ proves the claim.
\end{proof}

\subsection{Normalization and the tensor-power limit}\label{apphyb:limit}

Three facts complete the argument: the recovery steps give a lower bound on $J$ for each outcome, the resulting auxiliary weights sum to one by multilinearity, and the pinching cost grows sublinearly under repetition. We establish these facts in that order.

Apply the diagonal-filter instrument of Subsection~\ref{apphyb:preparation} independently to $n$ copies
of $\rho$, regrouping the copies held by each party. Denote its one-copy local factors by $K_{ki}$ and their effects by $P_{ki}=K_{ki}^{\dagger}K_{ki}$; at a classical party, these are $K_{kj}=A_{kj}$ and $P_{kj}=a_{kj}$. Its full repeated outcome is
$k^n=(k_1,\ldots,k_n)$, and the local factors and effects are
\begin{equation}\label{apphyb:repeated-instrument}
K_{k^n i}=\bigotimes_{r=1}^nK_{k_r i},\qquad
P_{k^n i}=\bigotimes_{r=1}^nP_{k_r i},\qquad
\sum_{k^n}\bigotimes_iP_{k^n i}=I.
\end{equation}
The last identity is the tensor power of the original completeness
relation, with tensor factors regrouped by party. Its actual unnormalized output
is $\gamma_{k^n}=\bigotimes_{r=1}^n\gamma_{k_r}$ up to the same
regrouping, with probability $p_{k^n}=\prod_{r=1}^np_{k_r}$.
For one such outcome, suppress $k^n$ in the notation and start with
\begin{equation}\label{apphyb:endpoint-sources}
S_1=\Tr_{A^n}(K_AT_A^{\otimes n}K_A^\dagger),\qquad
V=\Tr_{B^n}(K_BT_B^{\otimes n}K_B^\dagger).
\end{equation}
Ordinary data processing gives
$D(\Gamma_A\Vert\eta_A)\geq D(\Omega\Vert S_1)$.
Under the temporary strict-positivity assumptions, $S_1>0$. Every positive definite source satisfies $S\geq cS_0>0$ for some $c>0$. If $a\geq\alpha I>0$, positivity and $\mathcal R_j^{(n)}(S_0)=T$ give
\begin{equation}\label{apphyb:source-positive}
\mathcal M_{j,a}(S)\geq c\alpha N(T)=c\alpha S_0>0.
\end{equation}
Thus every successive source is positive definite, and the weighted recovery step applies at each stage.
For $m=3$, there is one classical register and one update, $S_{\mathrm{mid}}=\mathcal M_{2,a_2}(S_1)$. The general case repeats this update once per classical party. Starting from $S_1$, successively apply
$\mathcal M_{2,a_2},\ldots,\mathcal M_{m-1,a_{m-1}}$ and denote the last source by $S_{\mathrm{mid}}$. Each use of \eqref{apphyb:step-inequality} replaces the relative entropy with the old source by that with the new source. The intervening terms cancel. With
$\varepsilon_n=\sum_{j=2}^{m-1}\varepsilon_{j,n}$, this gives the following inequality. When $m=2$, the list of updates is empty, and we set $S_{\mathrm{mid}}=S_1$ and $\varepsilon_n=0$:
\begin{align}
J_n+p\varepsilon_n
&\geq D(\Omega\Vert S_{\mathrm{mid}})
 +D(\Gamma_B\Vert\eta_B)-D(\Omega\Vert S_0)\\
&\geq D\!\left(\Omega\,\middle\Vert\,
 \exp(\ln S_{\mathrm{mid}}+\ln V-\ln S_0)\right).
\label{apphyb:telescope}
\end{align}
The second line uses data processing at $B$ and then expands the three relative entropies.

For $R>0$, define the positive linear map
\begin{equation}\label{apphyb:lieb-linear-map}
\mathcal T_R(X)=\int_0^\infty(R+tI)^{-1}X(R+tI)^{-1}\,dt.
\end{equation}
Lieb's three-matrix trace inequality~\cite[Theorem 7]{Lieb1973} can be written as
\begin{equation}\label{apphyb:lieb-trace}
\Tr\exp(\ln X+\ln Y-\ln R)\leq\Tr X\,\mathcal T_R(Y)
\qquad(X,Y,R>0).
\end{equation}
Setting $X=V$, $Y=S_{\mathrm{mid}}$, and $R=S_0$ gives
\begin{equation}\label{apphyb:q}
q_n\coloneqq\Tr V\,\mathcal T_{S_0}(S_{\mathrm{mid}})
\geq\Tr\exp(\ln S_{\mathrm{mid}}+\ln V-\ln S_0).
\end{equation}
Together, \eqref{apphyb:telescope}, \eqref{apphyb:q}, and \eqref{apphyb:scalar} give the useful form
\begin{equation}\label{apphyb:J-bound}
J_n+p\varepsilon_n\geq p\ln(p/q_n)\geq p-q_n.
\end{equation}

The role of $q_n$ is to supply a normalization that is preserved by product completeness. In fact, $S_1=\Tr_{A^n}(P_AT_A^{\otimes n})$ is linear in the endpoint effect $P_A=K_A^\dagger K_A$. Each middle map is positive and linear in both its source and its diagonal weight. Finally, $V$ is linear in $P_B=K_B^\dagger K_B$. Thus $q_n$ is a nonnegative multilinear form in all local effects. At identity effects the source remains $S_0$ at every middle step. Spectral calculus gives $\mathcal T_{S_0}(S_0)=I$, because $\int_0^\infty s(s+t)^{-2}\,dt=1$ for every eigenvalue $s>0$. Hence
\begin{equation}\label{apphyb:q-normalization}
q_n(I,1,\ldots,1,I)=1,\qquad
\sum_{k^n}q_{n,k^n}=1.
\end{equation}
To see the second equality explicitly, let $\Lambda_n$ be the real linear functional on the tensor product of the endpoint Hermitian matrix spaces and the middle diagonal matrix spaces determined by
\begin{equation}\label{apphyb:normalizer-functional}
\Lambda_n(P_A\otimes a_2\otimes\cdots\otimes a_{m-1}\otimes P_B)
=q_n(P_A,a_2,\ldots,a_{m-1},P_B).
\end{equation}
The $n$-copy completeness identity gives
\begin{equation}\label{apphyb:q-completeness}
\sum_{k^n}q_{n,k^n}
=\Lambda_n\!\left(\sum_{k^n}\textstyle\bigotimes_i P_{k^n i}\right)
=\Lambda_n(I)=1.
\end{equation}
Here the middle effects are the diagonal weights. This argument needs only linearity; it does not require a positive coefficient operator on the full tensor product. Thus the numbers $q_{n,k^n}$ form an auxiliary probability distribution for the complete repeated instrument. The recovery references are fixed across outcomes, and this distribution need not factor across copies.

For a matrix $Y$ of dimension $d$, an eigenvalue of $Y^{\otimes n}$ is determined by the multiplicities of at most $d$ eigenvalues. Hence $\nu(Y^{\otimes n})\leq(n+1)^d$ and $\varepsilon_n=O(\ln n)$, independently of the outcome. Summing \eqref{apphyb:J-bound}, and using $\sum_{k^n}p_{k^n}=\sum_{k^n}q_{n,k^n}=1$, gives
$\sum_{k^n}J_{n,k^n}\geq-\varepsilon_n$.
Apply \eqref{apphyb:F-sum} to the $n$-copy instrument:
\begin{equation}\label{apphyb:finish}
n\mathcal C_m(\rho)+\varepsilon_n
\geq\sum_{k^n}\mathcal C_{m,\mathrm h}(\gamma_{k^n})
=n\sum_k\mathcal C_{m,\mathrm h}(\gamma_k).
\end{equation}
For clarity, the equality follows by writing, with zero-probability terms omitted,
\begin{equation}\label{apphyb:outcome-additivity}
\sum_{k^n}\left(\prod_{r=1}^np_{k_r}\right)
\sum_{r=1}^n\mathcal C_m(\gamma_{k_r}/p_{k_r})
=n\sum_kp_k\mathcal C_m(\gamma_k/p_k).
\end{equation}
Only the actual output states and their probabilities factor across copies; no such factorization of $q_n$ is needed. Divide \eqref{apphyb:finish} by $n$, let $n\to\infty$, and then divide by $\ln2$. This proves the $C_m$ assertion for the diagonal intermediate outputs $\gamma_k/p_k$. Applying the postponed channels in Subsection~\ref{apphyb:preparation} proves the inequality for the physical quantum outputs.

\subsection{Zero eigenvalues and zero-probability outcomes}\label{apphyb:boundary}

The preceding proof does not require a positivity assumption in the final theorem. First fix a positive definite hybrid input and a finite number $n$ of copies, suppressing the copy labels. Let $C$ contain all acted-on registers other than $A$, and let $K_C$ be their product filter. With factors grouped as $AE:C$, choose
\begin{equation}\label{apphyb:domination-constant}
c_0=\norm{(T_A^{-1/2}\otimes I_C)\rho(T_A^{-1/2}\otimes I_C)}.
\end{equation}
Then $\rho\leq c_0(T_A\otimes I_C)$, so
\begin{equation}\label{apphyb:marginal-domination}
\gamma\leq c_0\eta_A\otimes K_CK_C^\dagger,
\qquad
\Gamma_A\leq c_0\Tr(K_CK_C^\dagger)\eta_A.
\end{equation}
When filters approach singular operators in a bounded set, the scalar factor is uniformly bounded. The same argument applies to $\Gamma_B$ and to each $\Gamma_j$ with reference $a_jT_j$. For the fixed-reference rectangle bound, apply this domination argument directly to each $\tau_{\mathbf x}$ and its positive references. Uniformity is needed only along the filter limit at fixed $n$.

Consequently the cross-entropy terms have continuous limits on their supports. More explicitly, if $0\leq X\leq cY$, the contribution of an eigenvalue $0<\lambda<1$ of $Y$ to $-\Tr X\ln Y$ is at most $c(-\lambda\ln\lambda)$; the total contribution of eigenvalues approaching zero therefore vanishes. The pointwise bilinear bound $b(P,Q)\geq\Phi(P,Q)$ and the bound
$\mathcal C_{m,\mathrm h}(\gamma)\leq F-p+q_n+p\varepsilon_n$
extend by continuity to singular effects and zero weights. No perturbation of the completeness identity is needed: extend these pointwise bounds first, and sum them over the original complete family. For each fixed $n$, the normalizer $q_n$ is continuous because it is multilinear.

Finally replace an arbitrary hybrid input by
$(1-\delta)\rho+\delta I/d_{\mathrm{tot}}$.
This remains classical in the same registers and has positive definite blocks. Apply the proved entropy inequality and let $\delta\downarrow0$. Homogeneous conditional information is continuous in finite dimensions, including at a zero output operator. This also justifies every boundary case used in the preliminary reduction.

\subsection{The dual quantity}\label{apphyb:dual}

We return to the main text's convention of bits. Purification does not preserve the hybrid input hypothesis, so the $D_m$ assertion needs its own argument. Order the two quantum parties first, as $B_1=A,B_2=B$, followed by the classical parties. The chain identity is
\begin{equation}\label{apphyb:D-chain}
D_m(B_1;\ldots;B_m|E)
=\sum_{i=2}^m I(B_i;B_{<i}|B_{>i}E).
\end{equation}
Use the diagonal replacement instrument of Subsection~\ref{apphyb:preparation}, postponing its local preparation channels. For every summand the conditioning tail $B_{>i}$ is classical.

Fix a tail value $\mathbf t$. Let $\tau_{\mathbf t}$ be the corresponding unnormalized input on $B_iB_{<i}E$, and let $c_k(\mathbf t)$ be the product of the tail weights in outcome $k$. Taking this diagonal block of completeness gives
\begin{equation}\label{apphyb:tail-completeness}
\sum_k c_k(\mathbf t)\,
K_{ki}^\dagger K_{ki}\otimes
\bigotimes_{\ell<i}K_{k\ell}^\dagger K_{k\ell}=I_{B_iB_{<i}}.
\end{equation}
Thus $\{\sqrt{c_k(\mathbf t)}K_{ki}\otimes
\bigotimes_{\ell<i}K_{k\ell}\}_k$ is a complete bipartite separable instrument. Define its output on the tail block by
\begin{equation}\label{apphyb:tail-output}
\gamma_{k,\mathbf t}
=c_k(\mathbf t)
\left(K_{ki}\otimes\bigotimes_{\ell<i}K_{k\ell}\right)
\tau_{\mathbf t}
\left(K_{ki}\otimes\bigotimes_{\ell<i}K_{k\ell}\right)^{\dagger},
\end{equation}
with identities on $E$ implicit. This is precisely the $\mathbf t$ block of the diagonal intermediate output. The bipartite conditional-mutual-information theorem, in homogeneous form, gives
\begin{equation}\label{apphyb:tail-cmi}
\Ih(B_i;B_{<i}|E)_{\tau_{\mathbf t}}
\geq\sum_k\Ih(B_i';B_{<i}'|E)_{\gamma_{k,\mathbf t}}.
\end{equation}
Summing over $\mathbf t$ restores conditioning on the classical tail; summing over $i$ gives the desired $D_m$ inequality by \eqref{apphyb:D-chain}. Apply the postponed channels \eqref{apphyb:prepare-channel} for each outcome and use local data processing for $D_m$. This proves Theorem~\ref{thm:multi-hybrid} in full.

\section{Separable infinite-dimensional Hilbert spaces}\label{app:infinite}
We extend the two bipartite monotonicity results to systems with countable orthonormal bases. The entropy difference in \eqref{eq:cmi-definition} may then contain $\infty-\infty$, so we use Shirokov's definitions. The proof uses finite-dimensional input cutoffs and lower semicontinuity; it does not differentiate an infinite-dimensional entropy. The CEMI results of Section~\ref{sec:cemi}, including their bipartite case, and the multipartite results of Section~\ref{multi:section} are not extended here.

\Needspace{8\baselineskip}
\subsection{Definitions and scope}
All Hilbert spaces in this appendix are separable, and all outcome sets are at most countable. Operators defining Kraus outcomes are bounded. States are positive trace-class operators of trace one. A projector is a self-adjoint idempotent. For a normalized state $\sigma_{UV}$, define $I(U;V)_\sigma\coloneqq D(\sigma_{UV}\Vert\sigma_U\otimes\sigma_V)$ using quantum relative entropy, with logarithms base two. For positive trace-class $x$, set $\Ih(U;V)_x\coloneqq(\Tr x)I(U;V)_{x/\Tr x}$, with value zero at $x=0$.

Shirokov's extended conditional mutual information is
\begin{equation}\label{eq:infinite-cmi-definition}
I(A;B|E)_\rho\coloneqq
\sup_{P_A}\bigl\{\Ih(A;BE)_{\rho^{P_A}}-\Ih(A;E)_{\rho^{P_A}}\bigr\},
\end{equation}
where $P_A$ ranges over finite-rank projectors and $\rho^{P_A}\coloneqq(P_A\otimes I_{BE})\rho(P_A\otimes I_{BE})$. Each difference is finite because its $A$ support is finite dimensional. Exchanging $A$ and $B$ gives the same definition \cite[Theorem~2, Eqs.~(40)--(41), of the arXiv version]{ShirokovCorrelations2016}. Its homogeneous extension $\Ih$ on positive trace-class operators, defined as in \eqref{eq:homogeneous-cmi}, is nonnegative and lower semicontinuous in trace norm. The homogeneous quantity $\Ih$, with the success probability included, is nonincreasing under local trace-nonincreasing completely positive maps on $A$ or $B$. On normalized states, $I(A;B|E)$ is continuous whenever $A$ or $B$ has a fixed finite dimension \cite[Theorem~2 and Corollary~8]{ShirokovCorrelations2016}. Lower semicontinuity means that the value at a limit is bounded above by the limit inferior of the approximating values.

A \emph{countably separable instrument} has the representation \eqref{eq:separable-instrument} with countably many pairs $(j,\ell)$ and completeness \eqref{eq:coarse-completeness} in the strong operator topology: the partial sums applied to any vector converge to that vector. For a positive trace-class input, strong completeness makes the positive output sums converge in trace norm and preserves their total trace, also with an unchanged conditioning system. We distinguish this class from its closure in the topology of pointwise trace-norm convergence of channels, following \cite[Definition~2]{YamasakiEtAl2025}. For instruments, convergence refers to the channels retaining a fixed countable classical register assigned to one party. These classes coincide in finite dimensions but can differ in infinite dimensions.

\subsection{Conditional mutual information}
Countable classical registers are separable Hilbert spaces; no finite outcome entropy is required.

\Needspace{10\baselineskip}
\begin{theorem}[Infinite-dimensional conditional mutual information]\label{thm:infinite-cmi}
Let $\rho_{ABE}$ be a state on separable Hilbert spaces. Let $(A_k\otimes B_k)_k$ be a finite or countable product-Kraus family satisfying
\begin{equation}\label{eq:infinite-completeness}
\sum_k A_k^\dagger A_k\otimes B_k^\dagger B_k=I_{AB}
\quad\text{in the strong operator topology}.
\end{equation}
Define $x^k$ as in \eqref{eq:theorem-outputs} and $\omega\coloneqq\sum_k x^k\otimes\ket{k}\bra{k}_K$. Then, with values in $[0,+\infty]$,
\begin{equation}\label{eq:infinite-cmi-monotonicity}
I(A;B|E)_\rho\geq\sum_k\Ih(A';B'|E)_{x^k}
=I(A';B'|EK)_\omega.
\end{equation}
\end{theorem}
\begin{proof}
First let $A,B$ be finite dimensional, while $E,A',B'$ and the outcome set may be infinite. Fix $m$ outcomes. Their missing effect is
\begin{equation}\label{eq:infinite-tail-effect}
T_m\coloneqq I_{AB}-\sum_{k=1}^m A_k^\dagger A_k\otimes B_k^\dagger B_k
=\sum_{k>m}A_k^\dagger A_k\otimes B_k^\dagger B_k.
\end{equation}
The tail converges in norm on the finite-dimensional input. The cone of separable positive operators there is closed: its trace-one slice is the convex hull of the compact set of pure product states, which is compact in finite dimensions. Consequently, $T_m$ is a finite sum of effects $\lambda\ket a\bra a\otimes\ket b\bra b$. Such an effect has local Kraus factors $\sqrt\lambda\ket{a'_0}\bra a$ and $\ket{b'_0}\bra b$, for fixed unit output vectors $\ket{a'_0},\ket{b'_0}$. These outcomes complete the first $m$ to a finite product-Kraus instrument. Its output spaces are the finite spans of the ranges of $A_1,\ldots,A_m$ and $B_1,\ldots,B_m$, together with the prepared vectors.

Choose finite-rank projectors $R_r\to I_E$ strongly and normalize $(I_{AB}\otimes R_r)\rho(I_{AB}\otimes R_r)$ for all sufficiently large $r$, when its trace is nonzero. These states converge to $\rho$ in trace norm. Indeed, uniformly bounded projectors converging strongly to the identity satisfy $\|P_rxP_r-x\|_1\to0$ for every trace-class $x$: first check finite-rank $x$, and then approximate in trace norm. Theorem~\ref{thm:cmi} applies to the cutoff states and the completed finite instrument. The input conditional mutual information converges by finite-$A$ continuity; lower semicontinuity of the retained output terms and their nonnegativity give
\begin{equation}\label{eq:infinite-finite-input}
I(A;B|E)_\rho\geq\sum_{k=1}^m\Ih(A';B'|E)_{x^k}.
\end{equation}
Let $m$ increase. This proves the inequality for finite-dimensional inputs and arbitrary $E$, including its homogeneous version.

For general inputs, choose increasing finite-rank projectors $P_n\to I_A$ and $Q_n\to I_B$ strongly, and set
\begin{equation}\label{eq:infinite-input-cutoff}
\rho_n\coloneqq(P_n\otimes Q_n\otimes I_E)\rho(P_n\otimes Q_n\otimes I_E),
\end{equation}
without normalizing. The operators $A_kP_n$ and $B_kQ_n$ satisfy completeness on $\operatorname{ran}P_n\otimes\operatorname{ran}Q_n$. Put $x_n^k\coloneqq(A_k\otimes B_k\otimes I_E)\rho_n(A_k\otimes B_k\otimes I_E)^\dagger$. Local-operation monotonicity and the finite-input result give
\begin{equation}\label{eq:infinite-cutoff-bound}
I(A;B|E)_\rho\geq\Ih(A;B|E)_{\rho_n}
\geq\sum_k\Ih(A';B'|E)_{x_n^k}.
\end{equation}
For each $k$, $x_n^k\to x^k$ in trace norm. Lower semicontinuity and Fatou's lemma for nonnegative series now give
\begin{align}
I(A;B|E)_\rho
&\geq\liminf_{n\to\infty}\sum_k\Ih(A';B'|E)_{x_n^k}\label{eq:infinite-fatou-one}\\
&\geq\sum_k\liminf_{n\to\infty}\Ih(A';B'|E)_{x_n^k}\label{eq:infinite-fatou-two}\\
&\geq\sum_k\Ih(A';B'|E)_{x^k}.\label{eq:infinite-fatou-three}
\end{align}
If the input value is infinite, the same extended-real inequality holds without a finiteness assumption or an entropy subtraction.

For completeness, the classical average identity \eqref{eq:classical-average} remains valid for countable registers. When $A'$ is finite dimensional, the direct-sum identity for relative entropy gives
\begin{align}
I(A';B'EK)_\omega&=I(A';K)_\omega+\sum_k\Ih(A';B'E)_{x^k},\label{eq:infinite-flag-mi-first}\\
I(A';EK)_\omega&=I(A';K)_\omega+\sum_k\Ih(A';E)_{x^k}.\label{eq:infinite-flag-mi-second}
\end{align}
All these quantities are bounded by $2\log_2d_{A'}$, hence finite. Subtracting the second line from the first cancels $I(A';K)_\omega$ and gives the desired conditional average. For general $A'$, compress it by increasing finite-rank projectors $R_n\to I_{A'}$, without normalizing. Since $R_nR_{n+1}=R_n$, local-operation monotonicity makes each homogeneous compressed CMI increase; lower semicontinuity identifies its limit with the original value. This applies both to the full flagged state and to each outcome. Monotone convergence of the nonnegative series proves the equality in \eqref{eq:infinite-cmi-monotonicity}.
\end{proof}

\subsection{Squashed entanglement}
Shirokov considers two infinite-dimensional extensions \cite[Sections~4.2--4.3 of the arXiv version]{ShirokovSquashed2016}. The \emph{direct} definition is
\begin{equation}\label{eq:infinite-direct-squashed}
\Esq(A;B)_\rho\coloneqq\frac12\inf\bigl\{I(A;B|E)_\tau:
\Tr_E\tau=\rho,\ E\text{ separable}\bigr\}.
\end{equation}
The \emph{universal} extension is
\begin{equation}\label{eq:infinite-universal-squashed}
\widehat E_{\mathrm{sq}}(A;B)_\rho\coloneqq
\sup_{P_A,Q_B}E_{\mathrm{sq,h}}(A;B)_{(P_A\otimes Q_B)\rho(P_A\otimes Q_B)},
\end{equation}
where $P_A,Q_B$ are finite-rank projectors and $E_{\mathrm{sq,h}}(x)\coloneqq(\Tr x)\Esq(x/\Tr x)$ for positive trace-class $x$, with value zero at zero. On finite-dimensional local supports, both extensions agree with the finite-dimensional measure used in the main text. The universal extension is globally lower semicontinuous and satisfies
\begin{equation}\label{eq:infinite-two-definitions}
\Esq(A;B)_\rho\geq\widehat E_{\mathrm{sq}}(A;B)_\rho.
\end{equation}
Equality holds if $\min\{H(A)_\rho,H(B)_\rho,H(AB)_\rho\}<\infty$ \cite[Proposition~3C, Eq.~(38), of the arXiv version]{ShirokovSquashed2016}. We do not assume equality outside this domain. Define $\widehat E_{\mathrm{sq,h}}$ by the same homogeneous convention. Only the universal extension is covered by the strong-closure statement below; its global lower semicontinuity supplies the limiting argument.

\Needspace{12\baselineskip}
\begin{corollary}[Infinite-dimensional squashed entanglement]\label{cor:infinite-squashed}
For every countably separable instrument $(\cS_j)_j$ and state $\rho_{AB}$,
\begin{align}
\Esq(A;B)_\rho&\geq\sum_jE_{\mathrm{sq,h}}(A';B')_{\cS_j(\rho)},\label{eq:infinite-direct-monotonicity}\\
\widehat E_{\mathrm{sq}}(A;B)_\rho&\geq\sum_j\widehat E_{\mathrm{sq,h}}(A';B')_{\cS_j(\rho)}.\label{eq:infinite-universal-monotonicity}
\end{align}
The second inequality also holds for every strong limit of such instruments on a fixed countable outcome alphabet, with strong channel convergence as defined above. In particular, $\widehat E_{\mathrm{sq}}$ is nonincreasing under every channel in the strong closure of the countably separable channels. No energy or entropy bound is required.
\end{corollary}
\begin{proof}
For the direct definition, fix an arbitrary extension $\tau_{ABE}$ and form the countable output extensions \eqref{eq:refined-extensions}--\eqref{eq:coarse-output-extension}. The register $L=\ell^2(\mathbb N)$ is separable. Theorem~\ref{thm:infinite-cmi}, its countable classical average identity, and the definition of the output infima give
\begin{align}
\frac12I(A;B|E)_\tau
&\geq\frac12\sum_{j,\ell}\Ih(A';B'|E)_{y^{j\ell}}\label{eq:infinite-squashed-refined}\\
&=\frac12\sum_{j:p_j>0}p_jI(A';B'|EL)_{\tau^j}\label{eq:infinite-squashed-average}\\
&\geq\sum_jE_{\mathrm{sq,h}}(A';B')_{\cS_j(\rho)}.\label{eq:infinite-squashed-infimum}
\end{align}
Taking the infimum over $\tau$ proves \eqref{eq:infinite-direct-monotonicity}.

For the universal extension, take finite-rank $P_n,Q_n$ increasing strongly to the identities and set $\rho_n=(P_n\otimes Q_n)\rho(P_n\otimes Q_n)$. Its definition, the direct inequality just proved, and \eqref{eq:infinite-two-definitions} imply
\begin{align}
\widehat E_{\mathrm{sq}}(A;B)_\rho
&\geq E_{\mathrm{sq,h}}(A;B)_{\rho_n}\label{eq:infinite-universal-cutoff}\\
&\geq\sum_j E_{\mathrm{sq,h}}(A';B')_{\cS_j(\rho_n)}\label{eq:infinite-universal-direct}\\
&\geq\sum_j\widehat E_{\mathrm{sq,h}}(A';B')_{\cS_j(\rho_n)}.\label{eq:infinite-universal-comparison}
\end{align}
Each output converges in trace norm. Apply \eqref{eq:infinite-fatou-one}--\eqref{eq:infinite-fatou-three} with $\widehat E_{\mathrm{sq,h}}$ in place of $\Ih$: its lower semicontinuity, also valid at zero by nonnegativity, and Fatou's lemma prove \eqref{eq:infinite-universal-monotonicity}.

Finally, let $\Phi_r$ converge strongly to the flagged limit $\Phi$, and let $\Delta_J$ dephase the outcome register assigned to one party. Since $\Delta_J\circ\Phi=\Phi$ and dephasing is trace-norm contractive, $\Delta_J\circ\Phi_r\to\Phi$ strongly. The outcome blocks of each dephased channel form a countably separable instrument. For these instruments $(\cS_j^{(r)})_j$, strong convergence gives $\cS_j^{(r)}(\rho)\to\cS_j(\rho)$ in trace norm for each $j$. Lower semicontinuity and Fatou's lemma apply as above, with fixed input $\rho$. A single outcome gives the channel case.
\end{proof}

% END embedded infinite_dimensions.tex
\end{document}